\documentclass[a4paper]{amsart}
\usepackage[textwidth=398pt,textheight=700pt,centering]{geometry}

\usepackage{amssymb,amsmath,amsthm}
\IfFileExists{mathabx.sty}{\usepackage{mathabx}}{}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[fleqn,tbtags]{mathtools}
\usepackage{microtype}
\UseMicrotypeSet[expansion]{basictext}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Calder\'on formulas with unbounded weights},pdfauthor={Jan van Neerven}}

\let\le\leqslant
\let\ge\geqslant

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\D}{\mathsf D}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dt}{\,\frac{\mathrm dt}{t}}
\newcommand{\half}{\tfrac12}
\newcommand{\iprod}[2]{(#1\mid #2)}
\newcommand{\re}{\operatorname{Re}}

\title{Calder\'on formulas with unbounded weights}
\author{Jan van Neerven}
\address{Delft Institute of Applied Mathematics\\
Delft University of Technology\\
P.O. Box 5031\\
2600 GA Delft\\
The Netherlands}
\email{J.M.A.M.vanNeerven@tudelft.nl}
\date{2 January 2027}

\begin{document}

\begin{abstract}
We extend weighted Calder\'on formulas for sectorial operators to
unbounded weights. With $p(z)=z^{-1}\e^{-1/z}$ every entire function
$m(z)=\sum_{j\ge0}a_j z^j$ admits the representation
\[
  m(z)=\int_0^\infty B(1/t)p(tz)\dt,\qquad
  B(s)=\sum_{j\ge0}\frac{a_j}{j!}s^j\qquad(\re z>0).
\]
Replacing $z$ by a sectorial operator $A$ may cause the integral
to diverge. We determine how much heat regularisation suffices
to restore convergence. For every injective sectorial operator $A$
of angle at most $\phi<\pi/2$ with dense domain and range, the integral
\[
  \int_0^\infty B(1/t)p(tA)\e^{-\varepsilon A}x\dt
\]
converges in norm for every $x$ if $\varepsilon>0$ and
\[ \limsup_{s\to\infty}s^{-1/2}\log^+|B(s)|<2\sqrt{\varepsilon}\cos\phi. \]
If the reverse strict inequality holds, the integral can diverge
even for a diagonal operator on $\ell^2$. If the limsup is zero,
the regularised integrals converge as $\varepsilon\downarrow0$
precisely for $x\in\D(m(A))$, with limit $m(A)x$.

Without heat regularisation, a bound $B(s)=O(s^\ell)$ as
$s\to+\infty$, for an integer $\ell\ge0$, gives a domain criterion.
For $x\in\D(A^\ell)$ the integrals over $[1/R,\infty)$ converge
as $R\to\infty$ precisely when $x\in\D(m(A))$. Conversely, if the
spectral gaps are sufficiently small, convergence for every
$x\in\bigcap_{j\ge1}\D(A^j)$ forces polynomial growth of $B$ on the
positive ray. For $m$ of exponential type zero this forces $m$ to be
a polynomial.

For positive selfadjoint operators we characterise convergence on
the domain of $m(A)$. For the Cauchy problem for the Laplace equation
in a cylinder with arbitrary bounded cross-section, we obtain the
asymptotic worst-case error of the optimal truncation, including its
leading constant. Allowing the truncation parameter to depend on
the noisy data gives the same asymptotic error.
\end{abstract}
\maketitle

\section{Introduction}

In our earlier paper \cite{WC} we studied weighted Calder\'on formulas
with bounded weights. We now extend the theory to unbounded weights.
Given a \emph{kernel} $\psi$ and a measurable \emph{weight} $w$, we
consider the scalar and operator integrals
\begin{equation}\label{intro:calderon}
  m_w(z):=\int_0^\infty w(t)\psi(tz)\dt,\qquad
  \int_0^\infty w(t)\psi(tA)x\dt ,
\end{equation}
where $A$ is a sectorial operator (Section~\ref{sec:weighted}). We
call $m_w$ the \emph{symbol} represented by $w$. Under the hypotheses of Section~\ref{sec:weighted},
for bounded $w$ the second integral converges precisely for
$x\in\D(m_w(A))$ and then equals $m_w(A)x$, where $m_w(A)$ is the
closed operator defined by the extended Dunford calculus, that is,
the holomorphic functional calculus for sectorial operators extended
to unbounded functions by regularisation \cite[Section~2.2]{WC}.

Allowing unbounded weights makes it possible to represent every
entire function $m$ with a single kernel. The scalar formula then
holds throughout the right half-plane. The operator integral,
however, can diverge even when $m(A)=0$. This happens, for instance, for the
Dirichlet Laplacian $A=-\Delta$ on $L^2(0,1)$ and the symbol
\[
      m(z)=\cos(2\sqrt z)-1 .
\]
Indeed, $m$ vanishes at every eigenvalue $\pi^2n^2$ of $A$, yet the
integrals over $[a,\infty)$ are unbounded as $a\downarrow0$ for some
vector in the domain of every power of $A$ (Example~\ref{ex:cos}).

Writing the weight as $W(t)=B(1/t)$, we shall see that two different
growth conditions on $B$ along the positive ray govern the convergence
of these truncated integrals and of the integrals obtained after applying
the semigroup generated by $-A$. For $A=-\Delta$ this is the heat
semigroup, and in general we shall speak of \emph{heat regularisation}.
In Section~\ref{sec:unbounded} we establish these criteria for sectorial
operators. In Section~\ref{sec:hilbert} we use the spectral theorem to
study convergence on the domain of $m(A)$ and the effect of noise
on the approximation.

\subsection{Weighted Calder\'on formulas}\label{sec:weighted}
We use the sectors
\[
  \Sigma_\theta=\{z\in\C\setminus\{0\}:|\arg z|<\theta\}
  \quad(0<\theta<\pi),\qquad \Sigma_0=(0,\infty).
\]
Recall that a closed operator $A$ in a complex Banach space $X$ is
\emph{sectorial} if there is an $\omega\in[0,\pi)$ such that
\[
  \sigma(A)\subseteq\overline{\Sigma_\omega},\qquad
  \sup_{z\notin\overline{\Sigma_{\omega'}}}\|zR(z,A)\|<\infty
  \quad(\omega<\omega'<\pi),
\]
where $R(z,A)=(zI-A)^{-1}$. The infimum of these $\omega$ is the
\emph{angle} $\omega(A)$ of $A$.
Let $A$ be an injective sectorial operator with dense domain and dense
range in $X$, and let $\omega(A)<\theta<\pi$.
For a holomorphic kernel $\psi$ on $\Sigma_\theta$ the Hardy space
condition $\psi\in H^1(\Sigma_\theta)$ reads
\[
 \|\psi\|_{H^1(\Sigma_\theta)}:=
 \sup_{|\sigma|<\theta}\int_0^\infty
      |\psi(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r}<\infty .
\]
For such a kernel and $w\in L^\infty(0,\infty)$ the scalar integral
in \eqref{intro:calderon} converges absolutely and defines
a holomorphic function satisfying
\[
  \sup_{z\in\Sigma_\theta}|m_w(z)|
       \le\|w\|_\infty\|\psi\|_{H^1(\Sigma_\theta)} .
\]
The operator $m_w(A)$ may nevertheless be unbounded. Suppose that $\psi$
also satisfies the logarithmic moment condition
\[
 \bigl\|z\mapsto(\log z)\psi(z)\bigr\|_{H^1(\Sigma_\theta)}
 =\sup_{|\sigma|<\theta}\int_0^\infty
      |\log r+\ii\sigma|\,|\psi(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r}<\infty ,
\]
where $\log$ denotes the principal logarithm. Under this hypothesis we
proved in \cite[Theorem~3.4]{WC} that
\[
 \D(m_w(A))=\Bigl\{x\in X:
    \lim_{\substack{a\downarrow0\\ b\to\infty}}
       \int_a^b w(t)\psi(tA)x\dt\ \text{exists in }X\Bigr\}.
\]
On this domain the limit equals $m_w(A)x$.

For an entire function $m(z)=\sum_{j\ge0}a_jz^j$ put
\begin{equation}\label{intro:W}
 p(z)=z^{-1}\e^{-1/z},\qquad
 B(s)=\sum_{j\ge0}\frac{a_j}{j!}\,s^j,\qquad W(t)=B(1/t)\quad(t>0).
\end{equation}
The function $B$ is the Borel transform of the power series of $m$.
The substitution $s=1/t$ and termwise integration give the
Borel--Laplace formula (Lemma~\ref{lem:borel})
\[
 \int_0^\infty W(t)p(tz)\dt
 =\frac1z\int_0^\infty B(s)\e^{-s/z}\dd s=m(z)\qquad(\re z>0).
\]
Since $p$ is positive on $\Sigma_0$ and $\int_0^\infty p(t)\dt=1$,
boundedness of $W$ implies boundedness of $m$ on $\Sigma_0$.
The converse fails even for the symbol $\cos\sqrt z$ of the wave
propagator $\cos\sqrt A$, the solution operator at time one of the
wave equation $u''+Au=0$ with $u'(0)=0$. Indeed, both
$\e^{-z}$ and $\cos\sqrt z$ are bounded on $\Sigma_0$, yet the former
has the bounded weight $J_0(2t^{-1/2})$ and the latter an unbounded one
(Examples~\ref{ex:inverse} and~\ref{ex:cos}).

\subsection{Heat regularisation}
Return to the Dirichlet Laplacian on $L^2(0,1)$. At time one the
wave propagator is minus reflection,
\[
  (\cos\sqrt A\,f)(s)=-f(1-s)\qquad(f\in L^2(0,1)).
\]
At time two we obtain the identity, which accounts for the example
at the beginning of the paper. In both cases the truncated integrals
are unbounded on some vector in the domain of every power of $A$
(Example~\ref{ex:cos}).

To see how this can happen, consider the truncated symbols
\[
 P_{a,b}(z)=\int_a^bW(t)p(tz)\dt\qquad(0<a<b<\infty).
\]
They converge to $m(z)$ for each $z$ in the right half-plane.
To estimate $P_{a,b}$ uniformly in $a$ and $b$, we take absolute
values term by term in $B$. This loses the cancellations in the
integral and introduces the majorant series
\[
  m^*(r):=\sum_{j\ge0}|a_j|r^j\qquad(r\ge0).
\]
Lemma~\ref{lem:borel} gives, for $0<\theta<\pi/2$,
\[
 |P_{a,b}(z)|\le\frac1{\cos\theta}\,
     m^*\Bigl(\frac{|z|}{\cos\theta}\Bigr)\qquad(z\in\Sigma_\theta).
\]
For instance, when $m(z)=\cos\sqrt z$ we have $m^*(r)=\cosh\sqrt r$,
so the majorant grows exponentially in $\sqrt r$ even though
$\cos\sqrt A$ is bounded on $L^2(0,1)$.

An estimate in terms of $m^*$ can substantially overestimate the
regularisation needed. To retain cancellations in the series defining
$B$, we use
\begin{equation}\label{intro:type}
 \tau_+(F):=\limsup_{s\to\infty}\frac{\log^+|F(s)|}{\sqrt s},\qquad
 \varepsilon_{\rm c}(\phi):=\frac{\tau_+(B)^2}{4\cos^2\phi}\quad(0\le\phi<\pi/2),
\end{equation}
where $\log^+0=0$. The scale $\sqrt s$ comes from the two exponentials.
Indeed, for $z=r\e^{\ii\sigma}$ and $\varepsilon>0$,
\[
 |\e^{-s/z}\e^{-\varepsilon z}|
 =\exp\bigl(-\cos\sigma\,(s/r+\varepsilon r)\bigr)
 \le\exp\bigl(-2\cos\sigma\sqrt{\varepsilon s}\bigr).
\]
Equality holds at $r=\sqrt{s/\varepsilon}$. The factor
$\e^{-\varepsilon z}$ corresponds to the bounded analytic semigroup
generated by $-A$, the heat semigroup when $A=-\Delta$.

We write
\[
 P_R(A)x:=\int_{1/R}^\infty W(t)p(tA)x\dt \qquad(R>0).
\]
The limit at infinity exists for every $x\in X$ by
\eqref{PRsect}. We call the operators $P_R(A)$ the \emph{truncations}
of the operator integral, and the operators $P_R(A)\e^{-\varepsilon A}$
its \emph{heat-regularised truncations}. The following result gives
the sharp threshold for the regularisation parameter $\varepsilon$
for the class $\omega(A)\le\phi$. Convergence in operator norm is
asserted for each fixed $A$.

\begin{theorem}[Heat regularisation, Theorem~\ref{thm:sect}]\label{thm:intro}
Let $m$ be entire and let $A$ be injective and sectorial with dense
domain and range in $X$, with $\omega(A)\le\phi<\pi/2$.
For every $\varepsilon>\varepsilon_{\rm c}(\phi)$ the integral
\[
 I_\varepsilon x=\int_0^\infty W(t)p(tA)\e^{-\varepsilon A}x\dt
\]
converges for all $x\in X$ and $P_R(A)\e^{-\varepsilon A}\to I_\varepsilon$
in operator norm as $R\to\infty$. Conversely, for $A_\phi e_n=n\e^{\ii\phi}e_n$
on $\ell^2$, at each $0<\varepsilon<\varepsilon_{\rm c}(\phi)$ there exists an $x$ with
\[
 \sup_{R>0}\|P_R(A_\phi)\e^{-\varepsilon A_\phi}x\|=\infty .
\]
\end{theorem}

Thus every $\varepsilon>0$ is admissible for every such $A$
exactly when $\tau_+(B)=0$. At the other extreme, if $\tau_+(B)=\infty$,
no $\varepsilon>0$ suffices for $A_\phi$.

The condition $\tau_+(B)=0$ holds in particular if $m$ has exponential
type zero (Section~\ref{sec:conventions}), since
\[
 |B(s)|\le m^*(r)\e^{s/r}\le C_\delta\e^{\delta r+s/r}
 \qquad(s,r,\delta>0)
\]
by Lemma~\ref{lem:borel}\,(4). Take $r=\sqrt{s/\delta}$ and let
$\delta\downarrow0$. Even some entire functions of infinite order
satisfy $\tau_+(B)=0$, as we shall see in Example~\ref{ex:infinite}.

Suppose $\tau_+(B)=0$. To define $m(A)$ by the semigroup, fix
$\omega(A)<\theta<\pi/2$ and put, for $\varepsilon>0$,
\[
   g_\varepsilon(z)=\e^{-\varepsilon z}(m(z)-m(0)),\qquad
   \Theta_\varepsilon=m(0)\e^{-\varepsilon A}+g_\varepsilon(A).
\]
Since $g_\varepsilon\in H^1(\Sigma_\theta)$, the Dunford calculus gives
a bounded operator $\Theta_\varepsilon$ with symbol
$\e^{-\varepsilon z}m(z)$. We can therefore define $m(A)$ by
\[
 (x,y)\in\operatorname{graph}m(A)
 \quad\Longleftrightarrow\quad
 \Theta_\varepsilon x=\e^{-\varepsilon A}y .
\]
The definition is independent of $\varepsilon$ (Section~\ref{sec:sectorial}).

Theorem~\ref{thm:sect} then gives $I_\varepsilon=\Theta_\varepsilon$ and
\[
   \D(m(A))=\{x\in X:\lim_{\varepsilon\downarrow0}I_\varepsilon x
                 \ \text{exists in }X\},\qquad
   m(A)x=\lim_{\varepsilon\downarrow0} I_\varepsilon x .
\]
In fact, weak convergence along a single sequence
$\varepsilon_n\downarrow0$ already implies $x\in\D(m(A))$.

\subsection{Ordinary truncation}
We next consider the truncations $P_R(A)$ themselves, without heat
regularisation. We refer to this as \emph{ordinary truncation}.
For a polynomial $m$ of degree $k$,
integration by parts gives $P_R(A)x\to m(A)x$ for every $x\in\D(A^k)$
(Section~\ref{sec:truncsect}). In particular the truncations converge on
\[
   \D(A^\infty)=\bigcap_{j\ge1}\D(A^j).
\]
For general entire functions convergence on this space can also
be characterised in terms of the weight.

\begin{theorem}[Truncation, Theorem~\ref{thm:secttrunc}]
\label{thm:intro2}
Let $A$ be an injective sectorial operator of angle $\omega(A)<\pi/2$ with
dense domain and dense range in a Banach space $X$. Suppose that for
some $b\ge1$, $\kappa>1$ and $r_0\ge1$,
\[
 \sigma(A)\cap\{\lambda\in\C:r\le|\lambda|\le\kappa r^b\}\ne\emptyset
 \qquad(r\ge r_0).
\]
For every entire function $m$ the following are equivalent.
\begin{enumerate}
\item[\rm(1)] $\sup_{R>0}\|P_R(A)x\|<\infty$ for every $x\in\D(A^\infty)$.
\item[\rm(2)] For some integer $\ell\ge0$ and some $C>0$,
$|B(s)|\le C(1+s)^\ell$ for $s\ge0$.
\item[\rm(3)] $\lim_{R\to\infty}P_R(A)x$ exists for every $x\in\D(A^\infty)$.
\end{enumerate}
In this case $\tau_+(B)=0$, so that $m(A)$ is defined. Moreover,
$\D(A^\infty)\subseteq\D(m(A))$ and the limit is $m(A)x$
for every $x\in\D(A^\infty)$.
\end{theorem}

We refer to the hypothesis on $\sigma(A)$ in this theorem as the
\emph{gap condition}. Condition (2) alone gives convergence on
$\D(A^{\ell+1})$. On $\D(A^\ell)$ we have the exact criterion
\[
 \bigl\{x\in\D(A^\ell):\lim_{R\to\infty}P_R(A)x\ \text{exists}\bigr\}
        =\D(A^\ell)\cap\D(m(A)),
\]
again without the gap condition. The right-hand side can be a proper
subspace of $\D(A^\ell)$, even for an operator of angle zero
(Example~\ref{ex:integer}). For $\ell=0$ the weight is bounded,
as in Section~\ref{sec:weighted}. In Corollary~\ref{cor:endpoint}
we give a direct proof for all $\ell$ using the semigroup generated
by $-A^{-1}$. The necessity holds more generally. If $\tau_+(B)=0$
and $P_{R_n}(A)x$ converges weakly to $u$ along a single sequence
$R_n\to\infty$, then $x\in\D(m(A))$ and $u=m(A)x$.

For $m$ of exponential type zero, (2) forces $m$ to be a polynomial.
Thus, under the gap condition, for every transcendental entire
function $m$ of exponential type zero, that is, every such function
which is not a polynomial, there exists an
$x\in\D(A^\infty)$ with $\limsup_{R\to\infty}\|P_R(A)x\|=\infty$.
For transcendental $m$ of order less than one this conclusion holds
whenever $\sigma(A)$ is unbounded.
For $b=1$ the gaps are bounded on the logarithmic scale, whereas already
$b=2$ admits the spectrum $\{2^{2^n}:n\ge1\}$, whose successive ratios
tend to infinity. To see how the gap condition enters the proof, suppose
that the truncations are bounded on every vector in $\D(A^\infty)$.
This gives a polynomial bound for $P_R$ on the spectrum, uniformly in $R$.
An integration by parts recovers the primitive of $B$ from these
truncations. Choosing a point of the spectrum of suitable modulus
yields a polynomial bound for this primitive. By a half-disc estimate,
if the primitive is $O(s^\ell)$, then $B(s)=o(s^\ell)$.
If $m$ has exponential type zero, so does $w\mapsto B(w^2)$.
The half-plane Phragm\'en--Lindel\"of principle now extends the
polynomial bound from the real axis to the plane. For order less
than one, a sequence of expanding half-discs suffices, so the gap
condition can be dropped. At order one, however, the gaps matter.
Indeed, in Example~\ref{ex:sparse} we construct a transcendental symbol
of exponential type zero and a positive selfadjoint operator with
unbounded spectrum for which $P_R(A)\to m(A)$ in operator norm.

The restriction on the exponential type is also significant. For instance,
the truncations for $\e^{-z}$, of positive exponential type, converge
in operator norm (Example~\ref{ex:inverse}). Yet for the symbol of
order one and exponential type zero in Example~\ref{rem:sharp}, and
every positive injective selfadjoint operator $A$ in a Hilbert space
whose spectrum satisfies the gap condition, they are unbounded on a
vector in $\D(A^\infty)$, even though $m(A)$ is a positive contraction
mapping the entire Hilbert space into $\D(A^\infty)$.

The vector in $\D(A^\infty)$ with unbounded truncations need not
belong to $\D(m(A))$. To see when it does, suppose that $\tau_+(B)=0$
and that, for some $\omega(A)<\theta<\pi/2$ and some integer $k\ge0$,
\[
  \sup_{z\in\Sigma_\theta}\frac{|m(z)|}{(1+|z|)^k}<\infty .
\]
Then $\D(A^{k+1})\subseteq\D(m(A))$ without any restriction on the
gaps in the spectrum (Corollary~\ref{cor:sectdomain}). Thus whenever
the preceding divergence result applies, ordinary truncation fails
even on $\D(m(A))$. For bounded weights the logarithmic moment condition
in Section~\ref{sec:weighted} rules out this phenomenon.

\subsection{Selfadjoint operators and examples}
Now let $A$ be a positive injective selfadjoint operator in a complex
Hilbert space $H$. Since $\sigma(A)\subseteq[0,\infty)$ and $\ker A=\{0\}$,
the spectral theorem defines $F(A)$ for every Borel function $F$ on
$\Sigma_0$. This allows us to vary the regularisation and to study
ordinary convergence on the whole domain of $m(A)$.

The regularisation result now holds for \emph{every} entire function
$m$, provided we replace $\e^{-\varepsilon A}$ by $r_\varepsilon(A)$
for a family of Borel functions on $\Sigma_0$ satisfying
\[
  0\le r_\varepsilon\le1,\qquad
  \lim_{\varepsilon\downarrow0}r_\varepsilon(\xi)=1\quad(\xi>0),\qquad
  \sup_{\xi>0}m^*(\xi)r_\varepsilon(\xi)<\infty\quad(\varepsilon>0).
\]
Such a family always exists, for instance
$r_\varepsilon(\xi)=(1+\varepsilon m^*(\xi))^{-1}$.
Moreover, boundedness of the regularised integrals along a sequence
$\varepsilon_n\downarrow0$ already characterises the domain
(Theorem~\ref{thm:reg}).

In the divergence assertion following Theorem~\ref{thm:intro2} the
vector $x\in\D(A^\infty)$ belongs to $\D(m(A))$ as soon as
\[
  |m(\lambda)|\le C(1+\lambda)^k\qquad(\lambda\in\sigma(A))
\]
for some $C>0$ and some integer $k\ge0$ (Theorem~\ref{thm:trunc}). For every such
transcendental $m$, ordinary truncation thus fails on some vector
in $\D(m(A))$. Without
polynomial boundedness the truncated integrals may converge on all of
$\D(m(A))$. This happens if and only if
\[
 \sup_{R>0}\ \sup_{\lambda\in\sigma(A)\setminus\{0\}}
   \frac{|P_R(\lambda)|}{1+|m(\lambda)|}<\infty,
\]
as is the case for $m(z)=\cosh\sqrt z$. Indeed, its Taylor
coefficients $1/(2j)!$ are positive, so $m^*=m$ on $\Sigma_0$ and the
majorant bound gives the required estimate (Proposition~\ref{prop:criterion}
and Remark~\ref{rem:criterion}).

More generally, suppose that $B$ is nonnegative and nondecreasing on
$[0,\infty)$. This holds in particular when the Taylor coefficients
of $m$ are nonnegative. Then the operators $P_R(A)$ are positive
and increase with $R$, and the vectors $P_R(A)h$ are bounded
precisely when $h\in\D(m(A))$. In that case $P_R(A)h\to m(A)h$.
Operators $m(A)$ of this kind arise in ill-posed problems.
The truncated integrals,
which involve only the semigroup generated by $-A^{-1}$, provide a
regularisation method in the sense of \cite{EHN}
(Theorem~\ref{thm:posreg}\,(3)). For the Cauchy problem for the Laplace
equation in a cylinder we obtain an explicit error bound at height $y$
if an a priori bound for the solution at some height $Y>y$ is available
(Example~\ref{ex:cauchy}). Normalise this bound to one and let
$\delta$ bound the noise in the data. For every fixed bounded
cross-section of the cylinder the smallest worst-case error attainable
by truncation is asymptotic to
\[
 K_\gamma\delta^{1-\gamma}\bigl(\log(1/\delta)\bigr)^{\gamma-3/2},
       \qquad \gamma=(y/Y)^{2/3},
\]
where $K_\gamma$ is explicit. The same constant is optimal even when the
truncation parameter is chosen after observing the noisy data.
Indeed, a single datum involving only two eigenfunctions suffices to
realise, asymptotically, both the largest amplification of the noise
and the largest truncation error (Theorem~\ref{thm:cauchyrate}).

The transition from heat flow to wave propagation illustrates the
distinction between ordinary and heat-regularised truncation. For
$1\le\alpha\le2$ and $\tau>0$ consider the symbols
\[
  m(z)=E_\alpha(-\tau^\alpha z),\qquad
  E_\alpha(z):=\sum_{j\ge0}\frac{z^j}{\Gamma(\alpha j+1)} ,
\]
where $E_\alpha$ is the Mittag-Leffler function. At the endpoints
we recover the semigroup generated by $-A$ and the cosine operators,
\[
  E_1(-\tau A)=\e^{-\tau A},\qquad
  E_2(-\tau^2 A)=\cos(\tau\sqrt A).
\]
For $\alpha=1$ the truncated integrals converge in operator norm.
For $1<\alpha\le2$, however, the symbols have order $1/\alpha<1$,
so Theorem~\ref{thm:secttrunc} gives unbounded truncations on some
vector in $\D(A^\infty)$ whenever $\sigma(A)$ is unbounded.
Section~\ref{sec:examples} treats these examples in the more general
sectorial setting and discusses the connection with the inverse
generator problem, which asks whether the inverse of the generator of
a bounded $C_0$-semigroup again generates a bounded $C_0$-semigroup.

\emph{A related problem.}
In the opening example a nonzero symbol represents the zero
operator. Nonuniqueness can also occur one step earlier if a
nonzero weight represents the zero symbol. In the companion
paper \cite{NW} we study such weights for a kernel obtained from
a semigroup trace. There we also consider the positive operator
$N^2$, where $Ne_n=ne_n$ on an orthonormal basis $(e_n)_{n\ge1}$. An
entire function of $N^2$ is unitarily equivalent to the selfadjoint
generator of a unitary group of dilations whose eigenvalues are the
ordinates of the critical-line zeroes of the Riemann zeta function.
For this function the heat-regularised formula of
Theorem~\ref{thm:reg} holds, with a direct proof given in \cite[Theorem~7.2\,(3)]{NW},
whereas by Theorem~\ref{thm:trunc} the truncations are unbounded on
some vector in the domain of every power of $N^2$.

\subsection{Conventions}\label{sec:conventions}
Inner products are linear in the first variable.
Complex powers on the right half-plane are taken with the principal
logarithm. Elements of $X$ and $H$ are denoted by $x$ and $h$,
respectively. For symbols on $\Sigma_0$ the variable is $\xi$, or
$\lambda$ when it is a point of the spectrum.

For an entire function $m$ we use the conventions
\[
 \begin{aligned}
 \text{\emph{exponential type zero}}\quad
   &\Longleftrightarrow\quad
     \sup_{z\in\C}\e^{-\varepsilon|z|}|m(z)|<\infty
       &&\text{for every }\varepsilon>0,\\
 \text{\emph{order less than one}}\quad
   &\Longleftrightarrow\quad
     \sup_{z\in\C}\e^{-|z|^\rho}|m(z)|<\infty
       &&\text{for some }0\le\rho<1.
 \end{aligned}
\]
Order less than one implies exponential type zero.

\section{Entire symbols and unbounded weights}\label{sec:unbounded}

Throughout this section $A$ is an injective sectorial operator of angle
$\omega(A)<\pi/2$ with dense domain and dense range in a complex Banach
space $X$, $m(z)=\sum_{j\ge0}a_jz^j$ is an entire function, and $p$, $B$
and $W$ are given by \eqref{intro:W}. As in the introduction,
$\D(A^\infty)=\bigcap_{j\ge1}\D(A^j)$.

\subsection{The Borel--Laplace formula}
In this subsection we impose no restriction on the growth of $m$.
We write
\[
  m(z)=\sum_{j\ge0}a_jz^j,\qquad
  a_j=\frac{m^{(j)}(0)}{j!},\qquad \lim_{j\to\infty}|a_j|^{1/j}=0 .
\]
We recall from \eqref{intro:W} that
\[
 p(z)=z^{-1}\e^{-1/z},\qquad
 B(s)=\sum_{j\ge0}\frac{a_j}{j!}\,s^j,\qquad W(t)=B(1/t),
\]
and we write
\[
 m^*(r):=\sum_{j\ge0}|a_j|r^j,\qquad m_1^*(r):=\sum_{j\ge1}|a_j|r^j
 \qquad(r\ge0)
\]
for the majorant series of $m$ and of $m-a_0$. Since $m$ is entire, the
series defining $B$ converges on $\C$. Thus $W$ is continuous on
$(0,\infty)$, bounded on $[\delta,\infty)$ for every $\delta>0$, and
$W(t)\to a_0$ as $t\to\infty$. We put
\[
  W_1(t):=W(t)-a_0,\qquad\text{so that}\qquad
  W_1(1/s)=B(s)-a_0=\sum_{j\ge1}\frac{a_j}{j!}\,s^j .
\]

\begin{lemma}\label{lem:borel}
Let $m$, $p$, $B$, $W$ and $W_1$ be as above, and let $z=r\e^{\ii\sigma}$
with $r>0$ and $|\sigma|<\pi/2$.
\begin{enumerate}
\item[\rm(1)] The integral $\int_0^\infty W(t)p(tz)\dt$ converges
absolutely, with
\[
 \int_0^\infty |W(t)|\,|p(tz)|\dt
   \le\frac1{\cos\sigma}\,m^*\Bigl(\frac r{\cos\sigma}\Bigr),
\]
and its value is $m(z)$:
\[
 \int_0^\infty W(t)p(tz)\dt=m(z).
\]
Both assertions remain true if $W$, $m^*$ and $m$ are replaced by $W_1$,
$m_1^*$ and $m-a_0$.
\item[\rm(2)] The integral $\int_0^\infty B(s)\e^{-s/z}\dd s$ converges
absolutely, and
\[
 \frac1z\int_0^\infty B(s)\e^{-s/z}\dd s=m(z).
\]
\item[\rm(3)] For $R>0$ define
\[
 P_R(z):=\frac1z\int_0^R B(s)\e^{-s/z}\dd s .
\]
Then the following assertions hold:
\[
 P_R(z)=\int_{1/R}^\infty W(t)p(tz)\dt,\qquad
 \lim_{R\to\infty}P_R(z)=m(z),
\]
\[
 |P_R(z)|\le\frac1{\cos\sigma}
   \min\Bigl\{m^*\Bigl(\frac r{\cos\sigma}\Bigr),\
              \sup_{0\le s\le R}|B(s)|\Bigr\},
\]
and
\[
 P_R(z)=a_0-B(R)\e^{-R/z}+\int_0^RB'(s)\e^{-s/z}\dd s .
\]
\item[\rm(4)] For all $r\ge0$,
\[
 m^*(r)\le2\max_{|z|=2r}|m(z)| .
\]
In particular, if $m$ has exponential type zero, then
\[
   \sup_{r\ge0}\e^{-\varepsilon r}m^*(r)<\infty
      \qquad(\varepsilon>0).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
With the substitution $s=1/t$ we have $W(t)=B(s)$ and
$p(tz)\,\mathrm dt/t=z^{-1}\e^{-s/z}\dd s$, up to the orientation of the
interval of integration. Since $\re(1/z)=\cos\sigma/r$, we have
$|z^{-1}\e^{-s/z}|=r^{-1}\e^{-s\cos\sigma/r}$. Hence, for
$0\le a<b\le\infty$,
\[
   \int_a^b|W(t)|\,|p(tz)|\dt
     =\frac1r\int_{1/b}^{1/a}|B(s)|\,\e^{-s\cos\sigma/r}\dd s ,
\]
and whenever this quantity is finite,
\[
   \int_a^bW(t)p(tz)\dt=\frac1z\int_{1/b}^{1/a}B(s)\e^{-s/z}\dd s .
\]
We shall use the elementary integral
\[
   \int_0^\infty\frac{s^j}{j!}\,\e^{-cs}\dd s=\frac1{c^{j+1}}
   \qquad(\re c>0,\ j\ge0)
\]
for $c=\cos\sigma/r$ and for $c=1/z$.

(1) and (2): Since $|B(s)|\le\sum_{j\ge0}|a_j|s^j/j!$, the first choice of
$c$ gives
\[
   \frac1r\int_0^\infty|B(s)|\,\e^{-s\cos\sigma/r}\dd s
   \le\sum_{j\ge0}|a_j|\,\frac1r\Bigl(\frac r{\cos\sigma}\Bigr)^{j+1}
   =\frac1{\cos\sigma}\,m^*\Bigl(\frac r{\cos\sigma}\Bigr).
\]
This is the inequality in (1) and the absolute convergence in (2). It also
allows us to integrate the series for $B$ term by term, and the second
choice of $c$ gives
\[
   \frac1z\int_0^\infty B(s)\e^{-s/z}\dd s
   =\sum_{j\ge0}a_j\,\frac1z\,z^{j+1}=m(z).
\]
This proves (2) and, by the substitution, the identity in (1). For $W_1$
the same argument applies with the terms for $j=0$ omitted.

(3): The substitution on the interval $(1/R,\infty)$ gives the first
formula, and the convergence $P_R(z)\to m(z)$ as $R\to\infty$ follows from
(2). Next,
\[
   |P_R(z)|\le\frac1r\int_0^R|B(s)|\,\e^{-s\cos\sigma/r}\dd s .
\]
The right-hand side is at most the left-hand side of the estimate proved
above, and it is also at most
\[
   \sup_{0\le s\le R}|B(s)|\cdot\frac1r\int_0^\infty\e^{-s\cos\sigma/r}\dd s
   =\frac1{\cos\sigma}\sup_{0\le s\le R}|B(s)| .
\]
This gives the bound for $|P_R(z)|$. For the last identity we integrate by
parts, using $z^{-1}\e^{-s/z}=-\frac{\mathrm d}{\mathrm ds}\e^{-s/z}$ and
$B(0)=a_0$:
\[
   P_R(z)=-\Bigl[B(s)\e^{-s/z}\Bigr]_{s=0}^{s=R}+\int_0^RB'(s)\e^{-s/z}\dd s
   =a_0-B(R)\e^{-R/z}+\int_0^RB'(s)\e^{-s/z}\dd s .
\]

(4): Put $M_r=\max_{|z|=2r}|m(z)|$. Cauchy's estimate on the circle of
radius $2r$ gives $|a_j|(2r)^j\le M_r$ for all $j\ge0$. Hence
\[
   m^*(r)=\sum_{j\ge0}|a_j|r^j\le M_r\sum_{j\ge0}2^{-j}=2M_r .
\]
If $m$ has exponential type zero and $\varepsilon>0$, there is a constant
$C$ such that $|m(z)|\le C\e^{\varepsilon|z|/2}$ for all $z\in\C$. Then
$M_r\le C\e^{\varepsilon r}$, and the last assertion holds with
$C_\varepsilon=2C$.
\end{proof}

For $z>0$ the substitution $s=uz$ in part (2) gives
$m(z)=\int_0^\infty \e^{-u}B(uz)\dd u$, Borel's integral method of
summation applied to the power series of $m$ \cite[Section~8.5]{Hardy}.
The entire function $B$ has exponential type zero. Indeed, for each
$\varepsilon>0$ we have $|a_j|\le C_\varepsilon\varepsilon^j$ for all $j$,
so that $|B(s)|\le C_\varepsilon\e^{\varepsilon|s|}$. Its Laplace
transform on the right half-plane is
\[
   \int_0^\infty B(s)\e^{-\mu s}\dd s
       =\sum_{j\ge0}\frac{a_j}{\mu^{j+1}}=\frac1\mu m(1/\mu).
\]
This is the Laplace--Borel transform of $B$ in the terminology of
\cite[Lecture~9, p.~49, formula~(2)]{Kahane}.

For $m\equiv1$ we have $B\equiv1$ and $W\equiv1$, and part (1) of the lemma
reads
\[
   \int_0^\infty p(t\xi)\dt=1\qquad(\xi\in\Sigma_0).
\]
Since $p$ is positive on $\Sigma_0$, a bounded weight $W$ therefore gives
$|m(\xi)|\le\|W\|_\infty$ on $\Sigma_0$. A
symbol which is unbounded on the positive axis therefore always requires an
unbounded weight.

\subsection{The functional calculus}\label{sec:calculus}
Fix $\omega(A)<\theta<\pi/2$. For $g$ in the Hardy space
$H^1(\Sigma_\theta)$ of Section~\ref{sec:weighted} the Dunford calculus
gives \cite[Section~2]{WC}
\[
  g(A)=\frac1{2\pi\ii}\int_{\partial\Sigma_\delta}g(z)R(z,A)\dd z,
  \qquad R(z,A)=(zI-A)^{-1},\qquad \omega(A)<\delta<\theta,
\]
with $\partial\Sigma_\delta$ positively oriented. In particular,
\begin{equation}\label{dunford}
 \|g(A)\|\le\frac{M_\delta}{2\pi}\sum_{\sigma=\pm\delta}
          \int_0^\infty|g(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r},
 \qquad\text{where}\quad M_\delta:=\sup_{|\arg z|=\delta}\|zR(z,A)\|,
\end{equation}
and the calculus is multiplicative. Indeed, for $g,h\in H^1(\Sigma_\theta)$
we can take the product on any smaller sector $\Sigma_\eta$ with
$\omega(A)<\eta<\theta$, where both functions are bounded. We then have
$gh\in H^1(\Sigma_\eta)$ and $(gh)(A)=g(A)h(A)$
\cite[Section~2.2]{WC}. For $t>0$ we have
\[
 \|g(t\,\cdot)\|_{H^1(\Sigma_\theta)}=\|g\|_{H^1(\Sigma_\theta)},\qquad
 \lim_{s\to t}\|g(sA)-g(tA)\|=0 .
\]
The second assertion follows from \eqref{dunford} and the continuity of
dilations in $L^1((0,\infty),\mathrm dr/r)$.
For $0<a<b<\infty$ and $v\in L^\infty(a,b)$,
\begin{equation}\label{fubini}
 \int_a^bv(t)g(tA)\dt=G(A),\qquad\text{where}\quad G(z):=\int_a^bv(t)g(tz)\dt,
\end{equation}
by Fubini's theorem in the Dunford integral \cite[Proposition~3.1]{WC}.

\emph{The semigroup generated by $-A$.} Since $\omega(A)<\pi/2$, the
operator $-A$ generates a bounded analytic $C_0$-semigroup
$(\e^{-\varepsilon A})_{\varepsilon>0}$. Analyticity gives
$\e^{-\varepsilon A}X\subseteq\D(A^\infty)$, so the strong convergence
$\e^{-\varepsilon A}x\to x$ as $\varepsilon\downarrow0$ implies that
$\D(A^\infty)$ is dense in $X$. Analyticity also gives the injectivity
of $\e^{-\varepsilon A}$. Indeed, if $\e^{-\varepsilon A}x=0$,
then the analytic function $t\mapsto\e^{-tA}x$ vanishes for
$t\ge\varepsilon$, hence for all $t>0$, and letting $t\downarrow0$ gives
$x=0$. With
$e_\varepsilon(z)=\e^{-\varepsilon z}$ we have
\begin{equation}\label{semimodule}
 \e^{-\varepsilon A}g(A)=g(A)\e^{-\varepsilon A}=(e_\varepsilon g)(A)
 \qquad(g\in H^1(\Sigma_\theta))
\end{equation}
and, since $z^je_\varepsilon\in H^1(\Sigma_\theta)$ for $j\ge1$,
\begin{equation}\label{semipower}
 \e^{-\varepsilon A}A^jx=[z^je_\varepsilon](A)x
 \qquad(x\in\D(A^j),\ j\ge1);
\end{equation}
see \cite[Section~3.4]{Haase} and the multiplication rule in
\cite[Section~2.2]{WC}.

\emph{The semigroup generated by $-A^{-1}$.} Since
\[
 \D(A^{-1})=\operatorname{ran} A,\qquad
 \operatorname{ran} A^{-1}=\D(A),
\]
$A^{-1}$ is injective with dense domain and dense range. For every
$z\ne0$ with $z^{-1}\in\rho(A)$ a direct computation shows that
$z\in\rho(A^{-1})$ and
\[
   zR(z,A^{-1})=I-z^{-1}R(z^{-1},A).
\]
The same holds with the roles of $A$ and $A^{-1}$ interchanged.
Moreover, if $z$ lies outside the closed sector of angle $\omega(A)$,
then so does $z^{-1}$. Hence
\[
  \omega(A^{-1})=\omega(A),\qquad
  \sigma(A^{-1})\setminus\{0\}
     =\{\lambda^{-1}:\lambda\in\sigma(A)\setminus\{0\}\}.
\]
Thus $-A^{-1}$ generates the bounded analytic $C_0$-semigroup
$S(s)=\e^{-sA^{-1}}$. By analyticity, $S(s)X\subseteq\D(A^{-1})$
for $s>0$, and
\begin{equation}\label{dS}
   \frac{\mathrm d}{\mathrm ds}S(s)x=-A^{-1}S(s)x\qquad(x\in X,\ s>0).
\end{equation}
For $z=r\e^{\ii\sigma}\in\Sigma_\theta$ we have
\[
   |p(z)|=\frac1r\exp\Bigl(-\frac{\cos\sigma}{r}\Bigr),
   \qquad\text{and hence}\qquad
   \int_0^\infty|p(r\e^{\ii\sigma})|\,\frac{\mathrm dr}{r}
     =\int_0^\infty\e^{-u\cos\sigma}\dd u=\frac1{\cos\sigma}
\]
by the substitution $u=1/r$. Thus $p\in H^1(\Sigma_\theta)$. Moreover
$p(tz)=\varphi(1/(tz))$, where $\varphi(z)=z\e^{-z}$. Applying the
composition rule \cite[Section~2.4]{Haase} to $z\mapsto1/z$ gives
$p(tA)=\varphi(t^{-1}A^{-1})$. For generators $-G$ of bounded analytic
semigroups one has, by \eqref{semipower} and the boundedness of
$G\e^{-sG}$ \cite[Section~3.4]{Haase},
\[
   \varphi(sG)=sG\e^{-sG}\qquad(s>0).
\]
With $G=A^{-1}$ and $s=1/t$ these two facts give
\begin{equation}\label{pS}
   p(tA)=\varphi(sA^{-1})=sA^{-1}S(s)=t^{-1}A^{-1}S(1/t)\qquad(t>0).
\end{equation}
By analyticity the operators $s^nA^{-n}S(s)$, $s>0$, are uniformly bounded
for every $n\ge0$. For $x\in\D(A^{-1})$ this gives
\[
   \bigl\|s^nA^{-n}S(s)A^{-1}x\bigr\|
     =\frac1s\,\bigl\|s^{n+1}A^{-n-1}S(s)x\bigr\|\le\frac{C_{n+1}}{s}\,\|x\|,
\]
which tends to zero as $s\to\infty$. Thus $s^nA^{-n}S(s)y\to0$ for every
$y$ in the range of $A^{-1}$. This range is dense, and the operators are
uniformly bounded, so that the convergence extends to all of $X$:
\begin{equation}\label{decayS}
   \lim_{s\to\infty}s^nA^{-n}S(s)x=0\qquad(x\in X,\ n\ge0).
\end{equation}

\subsection{Truncations and the operator \texorpdfstring{$m(A)$}{m(A)}}\label{sec:sectorial}
At the endpoint $t=\infty$ we need no growth hypothesis on $m$.
Let $x\in X$ and $0<a<b<\infty$. By
\eqref{pS}, the substitution $s=1/t$, the identity \eqref{dS} and an
integration by parts,
\begin{align*}
 \int_a^bW(t)p(tA)x\dt
  &=\int_{1/b}^{1/a}B(s)A^{-1}S(s)x\dd s
   =-\int_{1/b}^{1/a}B(s)\,\frac{\mathrm d}{\mathrm ds}S(s)x\dd s\\
  &=B(1/b)S(1/b)x-B(1/a)S(1/a)x+\int_{1/b}^{1/a}B'(s)S(s)x\dd s .
\end{align*}
We let $b\to\infty$. Since $B(0)=a_0$ and the semigroup is strongly
continuous at zero, the first term tends to $a_0x$. Hence for every $R>0$ and
$x\in X$ the limit
\begin{equation}\label{PRsect}
 P_R(A)x:=\lim_{b\to\infty}\int_{1/R}^bW(t)p(tA)x\dt
   =a_0x-B(R)S(R)x+\int_0^RB'(s)S(s)x\dd s
\end{equation}
exists. The formula shows that the operators $P_R(A)$ are bounded,
uniformly for $R$ in bounded intervals, and that $R\mapsto P_R(A)x$ is
continuous. Comparing \eqref{PRsect} with the last identity in
Lemma~\ref{lem:borel}\,(3), we see that $P_R(A)$ is obtained from
$P_R(z)$ by replacing $\e^{-s/z}$ by $S(s)$.

To treat the other endpoint we multiply the symbol by $e_\varepsilon$.
Recall the definitions of $\tau_+(B)$ and $\varepsilon_{\rm c}(\phi)$ in \eqref{intro:type}.
Suppose that $\omega(A)\le\phi<\pi/2$ and $\varepsilon>\varepsilon_{\rm c}(\phi)$.
Choose $\phi<\theta<\pi/2$, $0<c'<c=\cos\theta$ and $\alpha$ such that
\[
           \tau_+(B)<\alpha<2c'\sqrt\varepsilon .
\]
Then $|B(s)-a_0|\le C_\alpha\e^{\alpha\sqrt s}$ for $s\ge1$ and
$B(s)-a_0=O(s)$ at zero. For $s>0$ we have
\begin{equation}\label{rayheat}
 \int_0^\infty \exp\bigl(-c(s/r+\varepsilon r)\bigr)\,\frac{\mathrm dr}{r^2}
 \le \frac{\exp(-2c'\sqrt{\varepsilon s})}{(c-c')s}.
\end{equation}
Indeed, use $s/r+\varepsilon r\ge2\sqrt{\varepsilon s}$ for the part
with coefficient $c'$ and integrate $\exp(-(c-c')s/r)$ against
$\mathrm dr/r^2$. The right-hand side of \eqref{rayheat} is integrable
against $|B(s)-a_0|\dd s$. By Lemma~\ref{lem:borel}\,(2) and Tonelli's
theorem, for $z=r\e^{\ii\sigma}$, $|\sigma|<\theta$,
\begin{align*}
 \int_0^\infty |(m(z)-a_0)e_\varepsilon(z)|\,\frac{\mathrm dr}{r}
 &\le\int_0^\infty |B(s)-a_0|
    \int_0^\infty\e^{-c(s/r+\varepsilon r)}\,\frac{\mathrm dr}{r^2}\dd s<\infty .
\end{align*}
The bound is uniform in $\sigma$. Thus $(m-a_0)e_\varepsilon\in H^1(\Sigma_\theta)$
and the Dunford calculus defines the bounded operator
\[
  \Theta_\varepsilon:=a_0\e^{-\varepsilon A}+[(m-a_0)e_\varepsilon](A).
\]

Suppose for the moment that $\tau_+(B)=0$. Then $\Theta_\varepsilon$
is defined for every $\varepsilon>0$ and we may use any
$\omega(A)<\theta<\pi/2$ in its definition.
By \eqref{semimodule} and the semigroup law,
\[
   \e^{-\varepsilon'A}\Theta_\varepsilon
   =a_0\e^{-(\varepsilon+\varepsilon')A}
     +[(m-a_0)e_\varepsilon e_{\varepsilon'}](A)
   =\Theta_{\varepsilon+\varepsilon'},
\]
and the same computation applies with the two factors in the opposite
order. Thus
\begin{equation}\label{Meps}
 \e^{-\varepsilon'A}\Theta_\varepsilon=\Theta_\varepsilon\e^{-\varepsilon'A}
     =\Theta_{\varepsilon+\varepsilon'}\qquad(\varepsilon,\varepsilon'>0).
\end{equation}
We define $m(A)$ by regularisation with the semigroup,
\[
 \D(m(A))=\{x\in X:\Theta_\varepsilon x\in\e^{-\varepsilon A}X\},\qquad
 m(A)x=(\e^{-\varepsilon A})^{-1}\Theta_\varepsilon x .
\]
This is a closed operator, since its graph is given by the equation
\begin{equation}\label{graph}
   \e^{-\varepsilon A}y=\Theta_\varepsilon x
\end{equation}
between bounded operators. Moreover, the graph is independent of $\varepsilon$. Indeed, if
\eqref{graph} holds, then applying $\e^{-\varepsilon'A}$ and using
\eqref{Meps} twice gives
\[
   \e^{-\varepsilon A}\e^{-\varepsilon'A}y
       =\e^{-\varepsilon'A}\Theta_\varepsilon x
       =\Theta_{\varepsilon+\varepsilon'}x
       =\e^{-\varepsilon A}\Theta_{\varepsilon'}x,
\]
and injectivity of $\e^{-\varepsilon A}$ gives
$\e^{-\varepsilon'A}y=\Theta_{\varepsilon'}x$.

In particular $m(A)$ is densely defined. In fact, for every $t>0$
and $x\in X$, \eqref{Meps} gives
\[
  \e^{-tA}x\in\D(m(A)),\qquad m(A)\e^{-tA}x=\Theta_t x .
\]
The union of the ranges of $\e^{-tA}$, $t>0$, is a core for $m(A)$.
Indeed, for $x\in\D(m(A))$ we have
$(\e^{-tA}x,\Theta_t x)=(\e^{-tA}x,\e^{-tA}m(A)x)\to(x,m(A)x)$ as
$t\downarrow0$.

If $m$ is a polynomial of degree $k$ and $x\in\D(A^k)$, then the definition
of $\Theta_\varepsilon$ and \eqref{semipower} give
\[
   \Theta_\varepsilon x
   =a_0\e^{-\varepsilon A}x+\sum_{j=1}^ka_j[z^je_\varepsilon](A)x
   =\e^{-\varepsilon A}\sum_{j=0}^ka_jA^jx .
\]
Thus $\D(A^k)\subseteq\D(m(A))$, and
\[
   m(A)x=\sum_{j=0}^ka_jA^jx\qquad(x\in\D(A^k)).
\]

\subsection{The sharp threshold for heat regularisation}\label{sec:threshold}
The sufficiency of the condition $\varepsilon>\varepsilon_{\rm c}(\phi)$ will follow
from \eqref{rayheat}. To prove necessity we must allow for cancellation
in the integral defining $P_R(z)$. We first explain how to recover
the growth of $B$ from these integrals.

Let $H$ be the entire primitive of $B$ vanishing at zero. Since
$\partial_RP_R(z)=B(R)\e^{-R/z}/z$, integration by parts gives
\begin{equation}\label{inversePR}
 H(R)=z\e^{R/z}P_R(z)-\int_0^R\e^{s/z}P_s(z)\dd s
       \qquad(R>0,\ \re z>0).
\end{equation}
We claim that
\begin{equation}\label{transfer}
 \tau_+(H)=\tau_+(B),\qquad
 H(s)=O(s^\ell)\ \Longrightarrow\ B(s)=o(s^\ell)
 \quad(s\to\infty,\ \ell\ge0).
\end{equation}
The point is to estimate $H'(R)$ from real values of $H$. We use
a half-disc estimate that will also serve in the proof of
Theorem~\ref{thm:secttrunc}.

Let $F$ be continuous on the half-disc $\re w\ge0$, $|w|\le r$,
and holomorphic in its interior. If $|F|\le M$ on the diameter and
$|F|\le M\e^L$ on the semicircle, with $M>0$ and $L\ge0$, then
\[
      |F(w)|\le M\exp(3L|w|/r).
\]
Indeed, put $q(z)=2z-z^2$. On the imaginary axis $\re q(z)\ge0$,
and for $|z|=1$ and $x=\re z\ge0$ we have
$\re q(z)=1+2x(1-x)\ge1$. The maximum modulus principle applied to
$F(w)\exp(-Lq(w/r))$ gives the estimate, since $|q(z)|\le3|z|$
for $|z|\le1$.

For $R>0$ and $0<h\le R/2$ put
\[
 L_R=1+\log^+\!\Bigl(\max_{|z|\le 3R/2}|H(z)|\Bigr),\qquad
 M_{R,h}=1+\max_{R-h\le s\le R+h}|H(s)|.
\]
We have $L_R=o(R)$. Indeed, for every $a>0$ the series for $B$
and integration along a segment give
\[
 |B(z)|\le m^*(a)\e^{|z|/a},\qquad
 |H(z)|\le m^*(a)|z|\e^{|z|/a}.
\]
Thus $\limsup_{R\to\infty}L_R/R\le 3/(2a)$ for every $a>0$.
Apply the half-disc estimate to $F_\pm(w)=H(R\pm\ii w)$ with
$r=h$, $M=M_{R,h}$ and $L=L_R$. The two half-discs together give
$|H(z)|\le\e^3 M_{R,h}$ on $|z-R|=h/L_R$. Hence Cauchy's estimate gives
\[
          |B(R)|=|H'(R)|\le \e^3\,\frac{L_R}{h}\,M_{R,h}.
\]
If $H(s)=O(s^\ell)$, take $h=R/2$. Then $M_{R,h}=O(R^\ell)$ and
$L_R/h\to0$, proving the second assertion of \eqref{transfer}.

To compare the types we keep $h$ fixed. If $\tau_+(H)<\infty$ and
$\alpha>\tau_+(H)$, then $M_{R,1}\le1+\e^{\alpha\sqrt{R+1}}$ for
large $R$. Taking $h=1$ in the derivative estimate and using
$\log L_R=O(\log R)$ gives $\tau_+(B)\le\alpha$. Letting
$\alpha\downarrow\tau_+(H)$ gives $\tau_+(B)\le\tau_+(H)$. The reverse inequality
$\tau_+(H)\le\tau_+(B)$ follows from
$|H(R)|\le R\max_{0\le s\le R}|B(s)|$. This also settles the case
$\tau_+(H)=\infty$.

In the following theorem the two endpoints in the improper integral
vary independently, with convergence in $X$.

\begin{theorem}[Heat regularisation]\label{thm:sect}
Let $m$ be entire, let $\omega(A)\le\phi<\pi/2$ and put
$\varepsilon_{\rm c}(\phi)=\tau_+(B)^2/(4\cos^2\phi)$.
\begin{enumerate}
\item[\rm(1)] For $\varepsilon>\varepsilon_{\rm c}(\phi)$ and all $x\in X$,
\[
 I_\varepsilon x:=\int_0^\infty W(t)p(tA)\e^{-\varepsilon A}x\dt
                 =\Theta_\varepsilon x .
\]
Moreover $P_R(A)\e^{-\varepsilon A}\to\Theta_\varepsilon$ in operator norm
as $R\to\infty$.
\item[\rm(2)] For $A_\phi e_n=n\e^{\ii\phi}e_n$ on $\ell^2$ with its maximal
domain $\{x\in\ell^2:(nx_n)_{n\ge1}\in\ell^2\}$, at every
$0<\varepsilon<\varepsilon_{\rm c}(\phi)$ there is an $x\in\ell^2$ for which
\[
 \limsup_{R\to\infty}\|P_R(A_\phi)\e^{-\varepsilon A_\phi}x\|=\infty .
\]
\item[\rm(3)] Suppose $\tau_+(B)=0$. Then $I_\varepsilon x\to m(A)x$ as
$\varepsilon\downarrow0$ for every $x\in\D(m(A))$. Conversely, if
$I_{\varepsilon_n}x\to y$ weakly for some $\varepsilon_n\downarrow0$,
then $x\in\D(m(A))$ and $m(A)x=y$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1) With $\theta$ as in \eqref{rayheat} let
$Q_{a,b}(z)=\int_a^bW_1(t)p(tz)\dt$ for $0<a<b<\infty$.
By \eqref{fubini}, \eqref{semimodule}, \eqref{pS} and \eqref{dS},
\begin{align*}
 \int_a^bW(t)p(tA)\e^{-\varepsilon A}x\dt
  &=a_0(S(1/b)-S(1/a))\e^{-\varepsilon A}x\\
  &\quad +(Q_{a,b}e_\varepsilon)(A)x .
\end{align*}
As $a\downarrow0$ and $b\to\infty$ we have $Q_{a,b}(z)\to m(z)-a_0$.
For $z=r\e^{\ii\sigma}$, $|\sigma|<\theta$,
\[
 |Q_{a,b}(z)e_\varepsilon(z)|
 \le\frac1r\int_0^\infty |B(s)-a_0|\e^{-c(s/r+\varepsilon r)}\dd s .
\]
By \eqref{rayheat} the right-hand side is integrable against
$\mathrm dr/r$. Dominated convergence on the two rays in \eqref{dunford}
therefore gives convergence of the second operator in norm to
$[(m-a_0)e_\varepsilon](A)$. For the constant term we have
$S(1/b)\to I$ strongly, while analyticity gives
\[
 \|S(R)\e^{-\varepsilon A}\|
 \le\|A^{-1}S(R)\|\,\|A\e^{-\varepsilon A}\|
 \le C_\varepsilon/R .
\]
This proves the integral identity. Taking $b\to\infty$ first and then
$R=1/a\to\infty$ gives the asserted norm convergence.

(2) The diagonal operator $A_\phi$ is sectorial of angle $\phi$.
Write $c=\cos\phi$ and $\lambda_n=n\e^{\ii\phi}$. Suppose that the
heat-regularised truncations $P_R(A_\phi)\e^{-\varepsilon A_\phi}$ are
bounded on each vector. The uniform boundedness
principle and evaluation on $e_n$ give
\[
  \sup_{s>0}|P_s(\lambda_n)|\le C_\varepsilon\e^{\varepsilon cn}.
\]
Applying \eqref{inversePR} with $z=\lambda_n$ yields
\[
 |H(R)|\le C_\varepsilon(1+c^{-1})n
                  \exp\bigl(c(R/n+\varepsilon n)\bigr).
\]
Taking $n=\lceil\sqrt{R/\varepsilon}\rceil$ gives
$\tau_+(H)\le2c\sqrt\varepsilon$, and hence $\varepsilon\ge \varepsilon_{\rm c}(\phi)$
by \eqref{transfer}. Since the truncations are locally bounded in
$R$ by \eqref{PRsect}, this proves (2).

(3) If $x\in\D(m(A))$, then by (1) and \eqref{graph},
$I_\varepsilon x=\Theta_\varepsilon x=\e^{-\varepsilon A}m(A)x\to m(A)x$ by
strong continuity of the semigroup. Conversely, suppose that
$I_{\varepsilon_n}x\to y$ weakly, and fix $\varepsilon>0$. By (1) and
\eqref{Meps},
\[
 \e^{-\varepsilon A}I_{\varepsilon_n}x
 =\e^{-\varepsilon A}\Theta_{\varepsilon_n}x
 =\Theta_{\varepsilon+\varepsilon_n}x
 =\e^{-\varepsilon_nA}\Theta_\varepsilon x\to \Theta_\varepsilon x
\]
in norm, while the left-hand side tends weakly to $\e^{-\varepsilon A}y$,
because bounded operators are weakly continuous.
Hence $\e^{-\varepsilon A}y=\Theta_\varepsilon x$, which is the equation
\eqref{graph} for the graph of $m(A)$.
\end{proof}

The two qualifications in this theorem are essential. First, the
constant term may prevent operator norm convergence at $t=\infty$.
For $m=1$ and $Ae_n=n^{-1}e_n$ on $\ell^2$ we have
$\|(I-S(1/b))\e^{-\varepsilon A}\|=1$ for every $b>0$.
Secondly, the threshold is sharp for the class of operators with
$\omega(A)\le\phi$, not for each operator in it. For
$A=I$ the scalar formula applies even without heat regularisation.
There is no uniform rate of convergence in (1) over this class.
Indeed, take
$m=1$ and $A_K=\bigl(\begin{smallmatrix}1&K\\0&1\end{smallmatrix}\bigr)$
on $\C^2$. Each $A_K$ is sectorial of angle zero. The error
$\Theta_\varepsilon-P_R(A_K)\e^{-\varepsilon A_K}$ equals $f_R(A_K)$
with $f_R(z)=\exp(-R/z-\varepsilon z)$. Its upper right entry is
$Kf_R'(1)=K(R-\varepsilon)\e^{-R-\varepsilon}$, which is unbounded in
$K$ for each $R>\varepsilon$. This reflects the growth of the constants
$M_\delta$ in \eqref{dunford}, which for $A_K$ are of order $K$. The
proof of (1) gives a rate of convergence depending only on $m$,
$\varepsilon$, the angle $\delta$ and the constant $M_\delta$.

The behaviour at a positive critical value
$\varepsilon=\varepsilon_{\rm c}(\phi)$ is not determined by the
threshold alone. Take
$A_0e_n=ne_n$ and consider
\[
  m(z)=\frac{\e^z-1}{z},\qquad m(z)=\e^z,\qquad m(z)=z\e^z ,
\]
with the removable value at zero in the first case. Since the coefficients
are nonnegative, $0\le P_R(n)\uparrow m(n)$. Strong convergence holds
exactly when $\sup_n\e^{-\varepsilon n}m(n)<\infty$, by dominated
convergence and uniform boundedness. Thus (1) and (2) give $\varepsilon_{\rm c}(0)=1$
in all three cases. At $\varepsilon=1$ the first limit holds in operator norm,
since $\e^{-n}m(n)\to0$ makes the tail uniformly small in $R$.
For the second, $P_R(A_0)\e^{-A_0}\to I$ strongly, yet the norm error
is one for every $R$ since $\e^{-n}P_R(n)\to0$ as $n\to\infty$.
For the third the heat-regularised truncations are unbounded on some
vector.

\subsection{Ordinary truncation}\label{sec:truncsect}
To study convergence without heat regularisation we begin with
polynomials. Consider first $m(z)=z^j$ with $j\ge1$, so that $a_0=0$ and
$B(s)=s^j/j!$. Let $x\in\D(A^j)$ and put
\[
   y_n=A^{j-n}x\quad(0\le n\le j),\qquad\text{so that}\qquad
   y_0=A^jx=:y,\quad y_j=x,\quad y_{n+1}=A^{-1}y_n .
\]
Then \eqref{PRsect} reads
\[
   P_R(A)x=-\frac{R^j}{j!}S(R)y_j+J_{j-1},\qquad\text{where}\qquad
   J_n:=\int_0^R\frac{s^n}{n!}\,S(s)y_{n+1}\dd s\quad(0\le n\le j-1).
\]
By \eqref{dS} we have
$S(s)y_{n+1}=A^{-1}S(s)y_n=-\frac{\mathrm d}{\mathrm ds}S(s)y_n$. Hence
$J_0=y-S(R)y$, and an integration by parts gives
\[
   J_n=-\frac{R^n}{n!}S(R)y_n+J_{n-1}\qquad(1\le n\le j-1).
\]
Adding these identities, and using $S(R)y_n=A^{-n}S(R)y$, we obtain
\[
   P_R(A)x=y-\sum_{n=0}^j\frac{R^n}{n!}A^{-n}S(R)y .
\]
For $j=0$ this identity is \eqref{PRsect} for $m\equiv1$. By
\eqref{decayS} every term of the sum tends to zero as $R\to\infty$, so that
$P_R(A)x\to y=A^jx$. By linearity, and by the formula for $m(A)$ on
$\D(A^k)$ in Section~\ref{sec:sectorial}, for a polynomial $m$ of degree
$k$ we obtain
\begin{equation}\label{polyconv}
   \lim_{R\to\infty}P_R(A)x=\sum_{j=0}^ka_jA^jx=m(A)x\qquad(x\in\D(A^k)).
\end{equation}
For the converse we first derive a criterion valid for every entire
symbol, then specialise to symbols of exponential type zero. We need
the following spectral inclusion for the Hille--Phillips calculus, which
assigns to the Laplace transform $\Phi$ of a bounded measure $\nu$ on
$[0,\infty)$ the operator $\Phi(G)=\int_{[0,\infty)}S(s)\dd\nu(s)$.
We include the short proof.

\begin{lemma}\label{lem:specincl}
Let $-G$ be the generator of a bounded $C_0$-semigroup $(S(s))_{s\ge0}$ on
$X$, let $\nu$ be a complex Borel measure of finite total variation on
$[0,\infty)$, and put
\[
 \Phi(c)=\int_{[0,\infty)}\e^{-sc}\dd\nu(s)\quad(\re c\ge0),\qquad
 \Phi(G)x=\int_{[0,\infty)}S(s)x\dd\nu(s)\quad(x\in X).
\]
If $\mu\in\sigma(G)$ and $\re\mu>0$, then $\Phi(\mu)\in\sigma(\Phi(G))$. In
particular $|\Phi(\mu)|\le\|\Phi(G)\|$.
\end{lemma}
\begin{proof}
The rescaled semigroup $(\e^{\mu r}S(r))_{r\ge0}$ has generator $\mu-G$.
The standard identity for the integral of a semigroup, applied to it, shows
that $\int_0^s\e^{\mu r}S(r)x\dd r$ belongs to $\D(G)$ for all $x\in X$ and
$s\ge0$, and that
\[
   (\mu-G)\int_0^s\e^{\mu r}S(r)x\dd r=\e^{\mu s}S(s)x-x .
\]
Multiplying by $\e^{-\mu s}$ we see that the operators
\[
   K_sx:=\int_0^s\e^{-\mu(s-r)}S(r)x\dd r\qquad(s\ge0)
\]
map $X$ into $\D(G)$ and satisfy
\[
   (\mu-G)K_sx=S(s)x-\e^{-\mu s}x\qquad(x\in X).
\]
Moreover,
\[
   \|K_s\|\le\sup_{r\ge0}\|S(r)\|\int_0^s\e^{-(s-r)\re\mu}\dd r
          \le\frac{\sup_{r\ge0}\|S(r)\|}{\re\mu},
\]
and $K_s$ commutes with $G$ on $\D(G)$, because the operators $S(r)$ do.
Put
\[
   Kx=\int_{[0,\infty)}K_sx\dd\nu(s)\qquad(x\in X).
\]
This defines a bounded operator, which commutes with $G$ on $\D(G)$. For
every $x\in X$ the function
$s\mapsto GK_sx=\mu K_sx-S(s)x+\e^{-\mu s}x$ is bounded and continuous.
Since $G$ is closed, it may therefore be taken under the integral sign:
$Kx\in\D(G)$ and
\[
    (\mu-G)Kx=\int_{[0,\infty)}\bigl(S(s)x-\e^{-\mu s}x\bigr)\dd\nu(s)
            =\Phi(G)x-\Phi(\mu)x .
\]
Suppose now that $\Phi(G)-\Phi(\mu)I$ is invertible, with inverse $Q$. Then
$(\mu-G)KQ=I$, so that $\mu-G$ is surjective. If $x\in\D(G)$ and
$(\mu-G)x=0$, then
\[
   (\Phi(G)-\Phi(\mu))x=(\mu-G)Kx=K(\mu-G)x=0,
\]
and hence $x=0$. Thus $\mu-G$ is a bijection from $\D(G)$ onto $X$. Since
$G$ is closed, this means that $\mu\in\rho(G)$, a contradiction. The last
assertion holds because the spectrum of a bounded operator is contained in
the closed disc whose radius is the norm of the operator.
\end{proof}

\begin{theorem}[Truncation for sectorial operators]\label{thm:secttrunc}
Let $A$ be an injective sectorial operator of angle $\omega(A)<\pi/2$ with
dense domain and dense range in a Banach space $X$, and suppose that
$\sigma(A)$ satisfies the gap condition: there exist $b\ge1$, $\kappa>1$
and $r_0\ge1$ such that
\[
 \sigma(A)\cap\{\lambda\in\C:r\le|\lambda|\le\kappa r^b\}\ne\emptyset
 \qquad(r\ge r_0).
\]
Let $m$ be entire. The following assertions are equivalent.
\begin{enumerate}
\item[\rm(1)] $\sup_{R>0}\|P_R(A)x\|<\infty$ for every $x\in\D(A^\infty)$.
\item[\rm(2)] For some integer $\ell\ge0$ and some $C>0$,
$|B(s)|\le C(1+s)^\ell$ for $s\ge0$.
\item[\rm(3)] $\lim_{R\to\infty}P_R(A)x$ exists for every $x\in\D(A^\infty)$.
\end{enumerate}
In this case $\tau_+(B)=0$, $\D(A^{\ell+1})\subseteq\D(m(A))$ and
$P_R(A)x\to m(A)x$ on $\D(A^{\ell+1})$. The implication from (2) to (3)
and this description of the limit hold without the gap condition.

If $m$ has exponential type zero, (1)--(3) hold if and only if $m$ is
a polynomial. In particular, if $m$ is transcendental of exponential
type zero, some $x\in\D(A^\infty)$ satisfies
\[
             \limsup_{R\to\infty}\|P_R(A)x\|=\infty .
\]
For transcendental $m$ of order less than one this conclusion holds
whenever $\sigma(A)$ is unbounded.
\end{theorem}
\begin{proof}
Assume (1). We first obtain a bound on the spectrum without any
restriction on the gaps.

\emph{Step 1.} We claim that there exist an integer $k\ge0$ and $M<\infty$
such that
\begin{equation}\label{uniformsect}
        \sup_{R>0}|P_R(\lambda)|\le M(1+|\lambda|)^k
                  \qquad(\lambda\in\sigma(A)\setminus\{0\}).
\end{equation}
Since the powers of $A$ are closed, $\D(A^\infty)$ is a Fr\'echet
space for the seminorms
\[
   x\mapsto\|A^jx\|\qquad(j=0,1,\ldots).
\]
The operators $P_R(A)$, $R>0$, restrict to continuous maps from this
space to $X$. By (1) they are pointwise bounded, so the uniform
boundedness principle for Fr\'echet spaces shows that they are
equicontinuous. Hence there are $k\ge0$ and $M_0<\infty$ with
\[
   \|P_R(A)x\|\le M_0\sum_{j=0}^k\|A^jx\|\qquad(x\in\D(A^\infty),\ R>0).
\]
For $y\in\D(A^\infty)$ the vector $x=(I+A)^{-k}y$ belongs to $\D(A^\infty)$, and
the operators $A^j(I+A)^{-k}$, $0\le j\le k$, are bounded. Hence
\[
   \|P_R(A)(I+A)^{-k}y\|\le M_0\sum_{j=0}^k\|A^j(I+A)^{-k}\|\,\|y\|
   \qquad(y\in\D(A^\infty),\ R>0).
\]
Since $\D(A^\infty)$ is dense in $X$ and the operators $P_R(A)(I+A)^{-k}$
are bounded, this estimate holds for all $y\in X$, and we obtain
\begin{equation}\label{regbound}
   \sup_{R>0}\|P_R(A)(I+A)^{-k}\|=:M_1<\infty .
\end{equation}
We now apply Lemma~\ref{lem:specincl} with $G=A^{-1}$. By \eqref{PRsect} we
have $P_R(A)=\Phi_R(A^{-1})$ for the measure
\[
   \nu_R=a_0\delta_0-B(R)\delta_R+B'(s)\mathbf 1_{[0,R]}(s)\dd s .
\]
By the last identity in Lemma~\ref{lem:borel}\,(3), with $z=1/c$, its
transform is $\Phi_R(c)=P_R(1/c)$. Furthermore
$(I+A)^{-1}=I-(I+A^{-1})^{-1}$, and the resolvent of the generator
$-A^{-1}$ is the Laplace transform of the semigroup:
\[
   (I+A^{-1})^{-1}=\int_0^\infty\e^{-s}S(s)\dd s .
\]
Hence $(I+A)^{-1}$ corresponds to the measure
$\varrho=\delta_0-\e^{-s}\dd s$, whose transform is $1-1/(1+c)=c/(1+c)$. By the semigroup
law and Fubini's theorem, convolution of measures corresponds to
composition of operators. Thus $P_R(A)(I+A)^{-k}$ corresponds to the
measure $\nu_R*\varrho^{*k}$, with transform $P_R(1/c)(c/(1+c))^k$. If
$\lambda\in\sigma(A)\setminus\{0\}$, then $\mu=1/\lambda\in\sigma(A^{-1})$
by Section~\ref{sec:calculus}, and $\re\mu>0$. At $c=\mu$ the transform
equals $P_R(\lambda)(1+\lambda)^{-k}$. The lemma and \eqref{regbound}
therefore give
\[
   |P_R(\lambda)|\,|1+\lambda|^{-k}\le M_1\qquad(R>0).
\]
Since $|1+\lambda|\le1+|\lambda|$, this proves \eqref{uniformsect}
with $M=M_1$.

\emph{Step 2.} We use the gap condition to prove (2).
For $R\ge r_0$ take $\lambda\in\sigma(A)$ with
$R\le|\lambda|\le\kappa R^b$. Since $|\e^{s/\lambda}|\le\e$ for
$0\le s\le R$, \eqref{inversePR} and \eqref{uniformsect} give
\begin{equation}\label{primitivebound}
 |H(R)|\le \e M(|\lambda|+R)(1+|\lambda|)^k
          \le C(1+R)^{b(k+1)} .
\end{equation}
By \eqref{transfer} we even have $B(R)=o(R^{b(k+1)})$.
Taking $\ell=\lceil b(k+1)\rceil$ gives (2).

Conversely, suppose (2) holds. Then $\tau_+(B)=0$. For $s\ge1$ and
$x\in\D(A^{\ell+1})$ the estimates of Section~\ref{sec:calculus} give
\begin{align*}
 \|B(s)A^{-1}S(s)x\|
 &=|B(s)|\,\|A^{-(\ell+2)}S(s)A^{\ell+1}x\|\\
 &\le C's^{-2}\|A^{\ell+1}x\|.
\end{align*}
Thus $P_R(A)x=P_1(A)x+\int_1^R B(s)A^{-1}S(s)x\dd s$ has a limit $y$
as $R\to\infty$. Since $\e^{-\varepsilon A}$ commutes with $p(tA)$
by \eqref{semimodule}, Theorem~\ref{thm:sect} gives
\[
 \e^{-\varepsilon A}y
 =\lim_{R\to\infty}P_R(A)\e^{-\varepsilon A}x=\Theta_\varepsilon x .
\]
By \eqref{graph} this proves the domain inclusion and identifies the limit.
Finally (3) implies (1) by local boundedness in \eqref{PRsect}.

\emph{Step 3.} Let $m$ have exponential type zero and suppose (2) holds.
The function $w\mapsto B(w^2)$ also has exponential type zero. Indeed,
for $\delta>0$ and $w\ne0$, taking $r=|w|/\sqrt\delta$ gives
\[
  |B(w^2)|\le m^*(r)\exp(|w|^2/r)\le C_\delta\e^{2\sqrt\delta|w|}.
\]
On the real axis we have $|B(w^2)|\le C(1+w^2)^\ell$. To extend the
bound to the plane, apply the half-disc estimate of
Section~\ref{sec:threshold} to
\[
        F(w)=\frac{B(-w^2)}{C(1+w)^{2\ell}}\qquad(\re w\ge0).
\]
On the imaginary axis $|F|\le1$. Since $|1+w|\ge1$ in the right
half-plane, the estimate for $B(w^2)$ allows us to take $M=1$ and
$L=o(R)$ on the half-disc of radius $R$. For fixed $w$, letting
$R\to\infty$ in $|F(w)|\le\exp(3L|w|/R)$ gives $|F(w)|\le1$.
Every $z\in\C$ is of the form $-w^2$ with $\re w\ge0$, whence
$|B(z)|\le C(1+\sqrt{|z|})^{2\ell}$. Cauchy's estimates show that $B$
and hence $m$ are polynomials. Conversely, for a polynomial $m$ we
have \eqref{polyconv}.

\emph{Step 4.} Suppose only that $\sigma(A)$ is unbounded, (1) holds
and $m$ has order less than one. For some $0<\rho<1$ we have
$m^*(r)\le C\exp(Cr^\rho)$ by Cauchy's estimates on the circle of
radius $2r$. Setting $r=|w|^{2/(1+\rho)}$ in the bound for $B(w^2)$
and integrating along a segment we obtain, with $\rho'=2\rho/(1+\rho)<1$,
\[
   |H(-w^2)|\le C(1+|w|)^2\exp(C|w|^{\rho'}).
\]
Choose $\lambda_j\in\sigma(A)$ with $R_j=\sqrt{|\lambda_j|}\to\infty$.
For $|t|\le R_j$ the first inequality of \eqref{primitivebound} applies
at $R=t^2$ with $\lambda=\lambda_j$, since it only uses $R\le|\lambda|$.
Thus $|H(t^2)|\le C_1R_j^{2(k+1)}=:M_j$ for large $j$.

Apply the same half-disc estimate to $F_j(w)=H(-w^2)/M_j$ with
$r=R_j$, $M=1$ and $L=C_2R_j^{\rho'}$. For $\re w\ge0$ and
$|w|\le R_j^{1-\rho'}$ this gives $|F_j(w)|\le\e^{3C_2}$.
By evenness we obtain $|H(-w^2)|\le C_3 M_j$ on the entire disc
$|w|\le R_j^{1-\rho'}$. Cauchy's estimate for its coefficient of degree
$n$ gives a bound $C_4 R_j^{2(k+1)-n(1-\rho')}$, which tends to zero if
$n>2(k+1)/(1-\rho')$. Consequently $H$, $B=H'$ and $m$ are polynomials.
\end{proof}

In Section~\ref{sec:endpoint} we return to condition (2) and determine
which vectors in $\D(A^\ell)$ have convergent truncations. We first
ask when the vector with unbounded truncations in
Theorem~\ref{thm:secttrunc} belongs to $\D(m(A))$. A polynomial bound
on $m$ in a sector suffices for the required domain inclusion.

\begin{corollary}[Domain inclusion and failure of truncation]\label{cor:sectdomain}
Suppose that $\tau_+(B)=0$ and that for some
$\omega(A)<\theta<\pi/2$, some integer $k\ge0$ and some $C>0$,
\[
   |m(z)|\le C(1+|z|)^k\qquad(z\in\Sigma_\theta).
\]
Then $\D(A^{k+1})\subseteq\D(m(A))$, without the gap condition.

Suppose in addition that $m$ is transcendental. If $m$ has exponential
type zero and $\sigma(A)$ satisfies the gap condition of
Theorem~\ref{thm:secttrunc}, there exists an
$x\in\D(A^\infty)\cap\D(m(A))$ such that
\[
       \limsup_{R\to\infty}\|P_R(A)x\|=\infty .
\]
For $m$ of order less than one the same conclusion holds whenever
$\sigma(A)$ is unbounded.
\end{corollary}
\begin{proof}
The operators $g(A)$ do not depend on the choice of the angle fixed in
Section~\ref{sec:calculus}, and we take it equal to $\theta$. Put
\[
   g(z)=\frac{m(z)-a_0}{(1+z)^{k+1}}\qquad(z\in\Sigma_\theta).
\]
For $z\in\Sigma_\theta$ we have $|1+z|^2\ge1+|z|^2\ge\half(1+|z|)^2$.
For $|z|\le1$ we have $|m(z)-a_0|\le m_1^*(1)|z|$, and for $|z|\ge1$ the
assumption gives $|m(z)-a_0|\le(C+|a_0|)(1+|z|)^k$. Hence there is a
constant $C'$ such that
\[
   |g(z)|\le C'\min\bigl\{|z|,|z|^{-1}\bigr\}\qquad(z\in\Sigma_\theta),
\]
so that $g\in H^1(\Sigma_\theta)$. Let $x\in\D(A^{k+1})$ and
$\varepsilon>0$. We have
\[
   (m-a_0)e_\varepsilon=\sum_{j=0}^{k+1}\binom{k+1}{j}\,
       (ge_{\varepsilon/2})\,(z^je_{\varepsilon/2}).
\]
By \eqref{semimodule} for the term $j=0$, and by the multiplicativity of
the calculus and \eqref{semipower} for the terms $j\ge1$, it follows that
\[
   [(m-a_0)e_\varepsilon](A)x
   =(ge_{\varepsilon/2})(A)\,\e^{-\varepsilon A/2}(I+A)^{k+1}x
   =\e^{-\varepsilon A}g(A)(I+A)^{k+1}x .
\]
Hence
\[
   \Theta_\varepsilon x=\e^{-\varepsilon A}\bigl(a_0x+g(A)(I+A)^{k+1}x\bigr).
\]
By \eqref{graph} this means that $x\in\D(m(A))$ and
$m(A)x=a_0x+g(A)(I+A)^{k+1}x$. Under either of the additional
hypotheses, Theorem~\ref{thm:secttrunc} supplies a vector in
$\D(A^\infty)$ with unbounded truncations. By the inclusion just
proved, this vector belongs to $\D(m(A))$.
\end{proof}

\begin{remark}\label{rem:sectremarks}
(i) The vector of Theorem~\ref{thm:secttrunc} need not belong to
$\D(m(A))$ in general, as we shall see in Remark~\ref{rem:criterion}.
For positive selfadjoint operators polynomial boundedness on the spectrum
suffices for the inclusion $\D(A^\infty)\subseteq\D(m(A))$
(Theorem~\ref{thm:trunc}).

(ii) The sector condition in Corollary~\ref{cor:sectdomain} restricts
both the symbol and the operator. Suppose $m$ is transcendental and
$|m(z)|\le C\exp(|z|^\rho)$ for some $0\le\rho<1$. If $m$ is polynomially
bounded on $\Sigma_\theta$, then
\[
 (2\pi-2\theta)\rho\ge\pi,\qquad\text{so that}\qquad
 \rho>\half,\quad \theta\le\pi\Bigl(1-\frac1{2\rho}\Bigr).
\]
Indeed, if $(2\pi-2\theta)\rho<\pi$, the Phragm\'en--Lindel\"of theorem
for a sector \cite[Section~5.61]{TitchTF} applies to $m(z)/(z-1)^k$
on the complementary sector of opening $2\pi-2\theta$, where $k$ is the
degree of the polynomial bound. The quotient is holomorphic there and
bounded on the boundary rays, since $|z-1|\ge\half(1+|z|)\sin\theta$
on these rays. The resulting global polynomial bound for $m$ would make
$m$ a polynomial. In particular, if $m$ has order at most one half, we
can take $\rho$ arbitrarily close to one half from above, ruling out
every $\theta>0$. This explains why the corollary applies to the
Mittag-Leffler functions of Example~\ref{ex:ML} in the indicated range
of angles but does not cover $\cos\sqrt z$.
\end{remark}

\subsection{Examples}\label{sec:examples}
The following family illustrates the role of the growth hypothesis in
Theorem~\ref{thm:secttrunc}. Consider the symbols
\[
   m(z)=E_\alpha(-\tau^\alpha z)\qquad(1\le\alpha\le2,\ \tau>0),
\]
where
\[
   E_\alpha(z)=\sum_{j\ge0}\frac{z^j}{\Gamma(\alpha j+1)}
\]
is the Mittag-Leffler function \cite[Section~18.1]{Erdelyi}.
The symbols are transcendental entire functions of order $1/\alpha$.
Indeed, by the coefficient formula for the order of an entire function
and Stirling's formula, their order is
\[
   \limsup_{j\to\infty}
   \frac{j\log j}{\log\Gamma(\alpha j+1)-\alpha j\log\tau}
   =\frac1\alpha .
\]
At the endpoints we have
\[
   E_1(-\tau z)=\e^{-\tau z},\qquad E_2(-\tau^2z)=\cos(\tau\sqrt z).
\]
For $x\in X$ the function $u(\tau)=E_\alpha(-\tau^\alpha A)x$ is, at least
formally, the solution of the fractional Cauchy problem
\[
   \partial_\tau^\alpha u+Au=0,\qquad u(0)=x,\qquad
   u'(0)=0\quad\text{if }\alpha>1,
\]
where $\partial_\tau^\alpha$ is the Caputo derivative. For the scalar
equation see \cite[Section~1.3]{Bazhlekova}.
If $1<\alpha<2$ and $\omega(A)<\pi(1-\alpha/2)$, the problem admits an
analytic solution operator, that is, a strongly continuous family of
solution operators which extends analytically to a sector, by
\cite[Theorem~2.14]{Bazhlekova} applied to $-A$. Indeed, we can choose
$\delta>0$ so small that
$\alpha(\pi/2+\delta)<\pi-\omega(A)$, and then
$\|\lambda^{\alpha-1}(\lambda^\alpha+A)^{-1}\|\le C/|\lambda|$
for $\lambda\in\Sigma_{\pi/2+\delta}$ by sectoriality.
For $\alpha=1$ the solution operators form the semigroup generated by
$-A$, and for $\alpha=2$ the formula gives the operators
$\cos(\tau\sqrt A)$, which are in general unbounded
(Example~\ref{ex:wave}). We treat the cases $\alpha=1$,
$1<\alpha<2$ and $\alpha=2$ in turn. As a concrete operator we shall use
the Laplacian. For $1<q<\infty$ the operator $-\Delta$ on $L^q(\R^d)$ is
injective and sectorial of angle zero, with dense domain and dense range,
and its spectrum is $[0,\infty)$. Both theorems therefore apply to it.

\begin{example}[Exponentials and inverses of generators]\label{ex:inverse}
Let $\tau>0$ and $m(z)=\e^{-\tau z}$, a transcendental entire function of
order one. Its Borel transform is
\[
   B(s)=\sum_{j\ge0}\frac{(-\tau s)^j}{(j!)^2}=J_0(2\sqrt{\tau s}),
   \qquad\text{so that}\qquad
   B'(s)=-\sqrt{\frac\tau s}\,J_1(2\sqrt{\tau s}),
\]
where $J_0$ and $J_1$ are Bessel functions. Here we used the power series
of $J_0$ and the identity $J_0'=-J_1$. Since $|J_0|\le1$ on the real line,
the weight is bounded by one, and \eqref{PRsect} reads
\[
   P_R(A)x=x-J_0(2\sqrt{\tau R})S(R)x
        -\int_0^R\sqrt{\frac\tau s}\,J_1(2\sqrt{\tau s})\,S(s)x\dd s .
\]
We claim that $P_R(A)\to\e^{-\tau A}$ in operator norm as $R\to\infty$, so
that
\begin{equation}\label{bessel}
 \e^{-\tau A}x=x-\lim_{R\to\infty}\int_0^R\sqrt{\frac\tau s}\,
       J_1(2\sqrt{\tau s})\,S(s)x\dd s\qquad(x\in X).
\end{equation}
Since $\e^{-\tau z}$ has exponential type $\tau$, this also shows that
the type zero hypothesis in the polynomial conclusion of
Theorem~\ref{thm:secttrunc} cannot be replaced by any positive
upper bound on the type.

To prove the claim we note that, by \eqref{pS} and the substitution
$s=1/t$,
\[
   P_R(A)x-P_1(A)x=\int_{1/R}^1W(t)p(tA)x\dt
       =\int_1^RB(s)A^{-1}S(s)x\dd s\qquad(R\ge1).
\]
Since $J_0(u)=O(u^{-1/2})$ as $u\to\infty$, we have $B(s)=O(s^{-1/4})$ as
$s\to\infty$. Moreover $\|A^{-1}S(s)\|\le C/s$, by the uniform boundedness
of the operators $sA^{-1}S(s)$ noted in Section~\ref{sec:calculus}. The
integrand is therefore $O(s^{-5/4})$ in operator norm, and the last
integral converges absolutely in operator norm as $R\to\infty$. Hence
$P_R(A)$ converges in operator norm to a bounded operator $T$.

Since $B$ is bounded on the positive ray, we have $\tau_+(B)=0$.
Thus Theorem~\ref{thm:sect}\,(1) gives, for every $\varepsilon>0$,
\[
 T\e^{-\varepsilon A}
 =\lim_{R\to\infty}P_R(A)\e^{-\varepsilon A}
 =\e^{-\varepsilon A}+[(e_\tau-1)e_\varepsilon](A)
 =\e^{-(\tau+\varepsilon)A},
\]
where the last equality follows from the semigroup calculus
\cite[Section~3.4]{Haase}. Strong continuity at zero gives
$T=\e^{-\tau A}$.

Thus by passing to the limit in \eqref{PRsect} we recover the Bessel
function formula \eqref{bessel} expressing the semigroup generated
by $-A$ in terms of the one generated by $-A^{-1}$.

This formula arises in the inverse generator
problem of deLaubenfels \cite{deL}, who asked whether the densely defined
inverse of the generator of a bounded $C_0$-semigroup again generates a
bounded $C_0$-semigroup. The answer is affirmative for bounded analytic
semigroups \cite{deL}. For exponentially stable semigroups see
\cite[Theorem~1]{GZT} and \cite[Lemma~3.2]{Zwart2} for the formula,
and \cite[Corollary~2.3]{Zwart1} for a logarithmic growth bound on
Hilbert spaces. Gomilko \cite[Theorem~3.2]{Gomilko} uses an exponentially
damped version for bounded semigroups. Counterexamples on Banach spaces
are given in \cite{GZT,Zwart2}; see \cite[Section~1.1]{LMV} for further
references. Lorist, Meyries and Veraar \cite[Theorem~1.2]{LMV} gave a
negative answer even on Hilbert spaces.
\end{example}

\begin{example}[Mittag-Leffler functions]\label{ex:ML}
Let $1<\alpha<2$ and $m(z)=E_\alpha(-z)$. This is a transcendental entire
function of order $1/\alpha\in(\half,1)$, and for every
$0<\theta<\pi(1-\alpha/2)$ there is a constant $C_\theta$ such that
\[
   |m(z)|\le\frac{C_\theta}{1+|z|}\qquad(z\in\Sigma_\theta).
\]
Indeed, for $|\arg z|\le\theta$ one has $|\arg(-z)|\ge\pi-\theta>\alpha\pi/2$.
The asymptotic expansion \cite[(1.28)]{Bazhlekova} with $\beta=1$ gives
$E_\alpha(-z)=O(|z|^{-1})$ uniformly in this closed sector as
$|z|\to\infty$, and on bounded sets the estimate follows by continuity.

Suppose that $\omega(A)<\pi(1-\alpha/2)$ and choose
$\omega(A)<\theta<\pi(1-\alpha/2)$. Then
$E_\alpha(-A):=m(A)$ is a bounded operator. To see this, consider the
function
\[
   g_0(z)=m(z)-\frac1{1+z}\qquad(z\in\Sigma_\theta).
\]
It is $O(|z|)$ as $z\to0$, because $m(0)=1$, and $O(|z|^{-1})$ as
$|z|\to\infty$, by the bound for $m$. Hence $g_0\in H^1(\Sigma_\theta)$.
Since $m-1=g_0-z(1+z)^{-1}$, we have
\[
   \Theta_\varepsilon=\e^{-\varepsilon A}+(g_0e_\varepsilon)(A)
        -[z(1+z)^{-1}e_\varepsilon](A).
\]
The second term equals $\e^{-\varepsilon A}g_0(A)$ by \eqref{semimodule}.
For the third term let $y\in X$ and $x=(I+A)^{-1}y$, and put
$g_1=z(1+z)^{-1}e_{\varepsilon/2}$, a function in $H^1(\Sigma_\theta)$. Then
$ze_\varepsilon=g_1e_{\varepsilon/2}+g_1\cdot(ze_{\varepsilon/2})$, and as in
the proof of Corollary~\ref{cor:sectdomain} we find
\[
   [ze_\varepsilon](A)x=g_1(A)\,\e^{-\varepsilon A/2}(I+A)x
     =(g_1e_{\varepsilon/2})(A)y=[z(1+z)^{-1}e_\varepsilon](A)y .
\]
On the other hand, $[ze_\varepsilon](A)x=\e^{-\varepsilon A}Ax
=\e^{-\varepsilon A}\bigl(y-(I+A)^{-1}y\bigr)$ by \eqref{semipower}.
Inserting this we obtain
\[
   \Theta_\varepsilon=\e^{-\varepsilon A}\bigl((I+A)^{-1}+g_0(A)\bigr)
   \qquad(\varepsilon>0).
\]
By \eqref{graph} this means that $\D(m(A))=X$ and
\[
   E_\alpha(-A)=(I+A)^{-1}+g_0(A).
\]
Since $E_\alpha$ has order $1/\alpha<1$, Theorem~\ref{thm:secttrunc}
shows that whenever $\sigma(A)$ is unbounded the truncated integrals
with the weight
\[
   W(t)=\sum_{j\ge0}\frac{(-1)^j}{\Gamma(\alpha j+1)\,j!}\,t^{-j}
\]
are nevertheless unbounded on some vector in $\D(A^\infty)$. This applies to
$-\Delta$ on $L^q(\R^d)$ for all $1<q<\infty$ and $1<\alpha<2$. Replacing
$A$ by $\tau^\alpha A$, which satisfies the same assumptions, gives the same
conclusions for $E_\alpha(-\tau^\alpha A)$.
\end{example}

\begin{example}[Cosine functions and wave propagators]\label{ex:wave}
Let $\tau>0$ and consider the transcendental entire function of order one
half
\[
   m_\tau(z)=\cos(\tau\sqrt z)=\sum_{j\ge0}\frac{(-\tau^2z)^j}{(2j)!},
   \qquad\text{with weight}\qquad
   W_\tau(t)=\sum_{j\ge0}\frac{(-\tau^2)^j}{(2j)!\,j!}\,t^{-j}.
\]
For every $A$ as in this section, $\cos(\tau\sqrt A):=m_\tau(A)$ is a
closed operator whose domain is characterised by the heat-regularised
integrals of Theorem~\ref{thm:sect}. Whenever $\sigma(A)$ is unbounded,
however, Theorem~\ref{thm:secttrunc} gives unbounded truncations on some
vector in $\D(A^\infty)$. We now identify the domain explicitly in two
examples.

(i) Let $A=-\Delta$ on $L^q(\R^d)$ with $1<q<\infty$. For
$f\in\mathcal S(\R^d)$ and $z\notin[0,\infty)$ we have
\[
   \widehat{R(z,A)f}(\xi)=\frac{\widehat f(\xi)}{z-|\xi|^2}.
\]
Indeed, the right-hand side is a Schwartz function and its inverse Fourier
transform solves the resolvent equation both in $L^2$ and in $L^q$.
For $g\in H^1(\Sigma_\theta)$ the Dunford integrals in these two spaces
therefore agree in $\mathcal S'(\R^d)$, as is seen by pairing with Schwartz
functions. In $L^2$, Plancherel's theorem and Cauchy's formula give
$\widehat{g(A)f}(\xi)=g(|\xi|^2)\widehat f(\xi)$ almost everywhere.
The function $e_\varepsilon$ itself does not belong to
$H^1(\Sigma_\theta)$, since $e_\varepsilon(0)=1$. However,
$\e^{-\varepsilon A}$ is the Gauss--Weierstrass semigroup, that is,
convolution with the heat kernel, whose Fourier transform is
$\e^{-\varepsilon|\cdot|^2}$. Since
$\Theta_\varepsilon=\e^{-\varepsilon A}+[(m_\tau-1)e_\varepsilon](A)$
with $(m_\tau-1)e_\varepsilon\in H^1(\Sigma_\theta)$, the heat
semigroup and the operators of Section~\ref{sec:sectorial} satisfy
\[
 \widehat{\e^{-\varepsilon A}f}=\e^{-\varepsilon|\cdot|^2}\widehat f,\qquad
 \widehat{\Theta_\varepsilon f}=
    \cos(\tau|\cdot|)\e^{-\varepsilon|\cdot|^2}\widehat f .
\]
By density these two identities hold in the sense of tempered
distributions for all $f\in L^q(\R^d)$.

The function $\cos(\tau|\cdot|)$ is a power series in $|\cdot|^2$ and
therefore smooth. Its derivatives of all orders are bounded on the unit
ball by continuity. Outside this ball the same follows by the chain rule,
since the derivatives of order $n\ge1$ of $|\cdot|$ are homogeneous of
degree $1-n$. Consequently, multiplication by $\cos(\tau|\cdot|)$ maps
tempered distributions to tempered distributions. Let $f$ and $g$ belong
to $L^q(\R^d)$ and consider the tempered distribution
\[
   T=\widehat g-\cos(\tau|\cdot|)\,\widehat f .
\]
The equation \eqref{graph}, with $f$ and $g$ in the roles of $x$ and $y$,
says that $\exp(-\varepsilon|\cdot|^2)\,T=0$. Multiplication by
$\exp(\varepsilon|\cdot|^2)$ maps $C_c^\infty(\R^d)$ onto itself, and
$C_c^\infty(\R^d)$ is dense in the Schwartz space. The equation is therefore
equivalent to $T=0$, that is, to
\[
   \widehat g=\cos(\tau|\cdot|)\,\widehat f
\]
in the sense of tempered distributions. The maximal domain is therefore
\[
  \D(\cos(\tau\sqrt{-\Delta}))=
  \bigl\{f\in L^q(\R^d):\mathcal F^{-1}
      \bigl(\cos(\tau|\cdot|)\widehat f\bigr)\in L^q(\R^d)\bigr\},
\]
where $\mathcal F$ denotes the Fourier transform. The operator maps $f$
to $u(\tau)$ for the wave equation
\[
   u_{tt}=\Delta u,\qquad u(0)=f,\qquad u_t(0)=0 .
\]
For $d\ge2$ and $q\ne2$ this operator is unbounded, as follows from the
sharp estimate below. Its domain nevertheless contains $\D(A^n)$ for $2n>d$.
Indeed, all derivatives of the function $\cos(\tau|\cdot|)(1+|\cdot|^2)^{-n}$ are bounded by constant
multiples of $(1+|\cdot|^2)^{-n}$, and hence integrable if $2n>d$. Its
inverse Fourier transform $\Phi$ therefore decays faster than every power
at infinity, and is integrable. If $f\in\D(A^n)$, then
$f=(I-\Delta)^{-n}f_0$ for some $f_0\in L^q(\R^d)$, and
\[
   \cos(\tau|\cdot|)\,\widehat f
     =\cos(\tau|\cdot|)(1+|\cdot|^2)^{-n}\,\widehat{f_0}
     =\widehat{\Phi*f_0},
\]
where $\Phi*f_0\in L^q(\R^d)$ by Young's inequality.

More precisely, for $s\ge0$ the Bessel potential spaces satisfy
\[
   (I-\Delta)^{-s/2}L^q(\R^d)\subseteq\D(\cos(\tau\sqrt{-\Delta}))
       \quad\Longleftrightarrow\quad
   s\ge(d-1)\Bigl|\frac12-\frac1q\Bigr|.
\]
Indeed, by the closed graph theorem the inclusion is equivalent to
boundedness of $\cos(\tau\sqrt{-\Delta})(I-\Delta)^{-s/2}$ on $L^q(\R^d)$.
The stated range follows from the sharp fixed-time estimates of
Miyachi \cite{Miyachi} and Peral \cite[Part~I, Theorem~2, p.~119]{Peral}.
For clarity we give the reduction to the familiar formulation of these
estimates for the half-wave propagator $\e^{\ii\tau\sqrt{-\Delta}}$
(see also \cite{FP}). Recall that a bounded measurable function $\Psi$
on $\R^d$ is an \emph{$L^q$ multiplier} if the operator
$f\mapsto\mathcal F^{-1}(\Psi\widehat f)$, defined for Schwartz
functions $f$, extends to a bounded operator on $L^q(\R^d)$. By the
Mihlin multiplier theorem this is the case for every $1<q<\infty$ if
$\Psi$ satisfies the Mihlin estimates
$|\partial^\alpha\Psi(\xi)|\le C_\alpha|\xi|^{-|\alpha|}$ for $\xi\ne0$
and all multi-indices $\alpha$ with $|\alpha|\le\lfloor d/2\rfloor+1$.
By dilation and the Mihlin multiplier theorem we may take $\tau=1$.

Write $r=|\xi|$ and $b_s(\xi)=(1+|\xi|^2)^{-s/2}$. The estimate for the
half-wave propagator says that $b_s(\xi)\e^{\ii r}$ is an $L^q$
multiplier exactly in the stated range. Averaging this multiplier with
its conjugate gives sufficiency. Conversely, suppose
that $b_s(\xi)\cos r$ is a multiplier. Conjugation with the modulation
$f\mapsto\e^{\ii x_j}f$, an isometry of $L^q(\R^d)$, translates a
multiplier by the coordinate vector $e_j$. Hence
$b_s(\xi)\cos|\xi+e_j|$ is a multiplier for each $j$, since
$b_s(\xi)/b_s(\xi+e_j)$ satisfies the Mihlin estimates. Put
$d_j=|\xi+e_j|-r$ and use
\[
 \sin r\,\sin d_j=\cos r\,\cos d_j-\cos|\xi+e_j| .
\]
For large $r$ we have $d_j=\xi_j/r+O(r^{-1})$ and
$\partial^\alpha d_j=O(r^{-|\alpha|})$, by integrating the derivative
of $|\cdot|$ along a unit segment. Thus $\sum_j\sin^2 d_j$ is bounded
away from zero there. With a smooth cutoff to large $r$, the factors
$\sin d_j$, $\cos d_j$ and $(\sum_j\sin^2 d_j)^{-1}$ satisfy the Mihlin
estimates. Multiplying the identities by $b_s\sin d_j$, summing over $j$
and dividing by $\sum_j\sin^2 d_j$ now shows that $b_s\sin r$ is a
multiplier after a smooth cutoff to large $r$. Near the origin the
Mihlin estimates apply directly. Hence $b_s\e^{\ii r}$
is a multiplier, proving necessity. Taking $s=0$ gives the asserted
unboundedness for $d\ge2$ and $q\ne2$.

By Theorem~\ref{thm:sect} the heat-regularised integrals exist for every
$\varepsilon>0$ and every $f\in L^q(\R^d)$. As $\varepsilon\downarrow0$
they converge in $L^q(\R^d)$ precisely for the initial data $f$ for which
$u(\tau)\in L^q(\R^d)$. By Theorem~\ref{thm:secttrunc} the truncated
integrals are unbounded for some
\[
 f\in\D(A^\infty)=\bigcap_{k\ge0}W^{k,q}(\R^d)
 =\bigl\{g\in L^q(\R^d):\partial^\alpha g\in L^q(\R^d)
                    \ \text{for every multi-index }\alpha\bigr\}.
\]
Here the derivatives are weak derivatives. The preceding inclusion gives
$f\in\D(\cos(\tau\sqrt{-\Delta}))$. Thus even for $q=2$, when the wave
propagator is a contraction, its truncations can be unbounded.

(ii) A nonnormal example shows how little the values of the symbol on
the spectrum alone may tell us about the domain. Take $\tau=1$ and
let $\Lambda$ be the positive selfadjoint operator on $\ell^2$ given by
\[
  (\Lambda h)_n=\lambda_n h_n,\qquad \lambda_n=\pi^2(n-\half)^2,\qquad
  \D(\Lambda)=\{h\in\ell^2:(\lambda_n h_n)_{n\ge1}\in\ell^2\}.
\]
On $\ell^2\oplus\ell^2$ define
\[
 A=\begin{pmatrix}\Lambda&\Lambda\\0&\Lambda\end{pmatrix},\qquad
 \D(A)=\D(\Lambda)\oplus\D(\Lambda).
\]
Each $\lambda_n$ is an eigenvalue of $A$. For $z\notin\sigma(\Lambda)$ put
$Q=(z-\Lambda)^{-1}$. Direct multiplication gives
\[
 (z-A)^{-1}=\begin{pmatrix}Q&\Lambda Q^2\\0&Q\end{pmatrix}.
\]
In particular $A$ has bounded inverse and $\sigma(A)=\sigma(\Lambda)$. Outside
every sector $\Sigma_\theta$ with $\theta>0$ both $zQ$ and $\Lambda Q=zQ-I$
are uniformly bounded. Thus $A$ is sectorial of angle zero.

The function $m(z)=\cos\sqrt z$ vanishes at every $\lambda_n$, so
$m(\Lambda)=0$. On the two-dimensional subspace corresponding to the $n$th
coordinate in each copy of $\ell^2$, the restriction $A_n$ satisfies
$(A_n-\lambda_n I)^2=0$. Taylor's formula gives
\[
 m(A_n)=
 \begin{pmatrix}0&\lambda_nm'(\lambda_n)\\0&0\end{pmatrix}
 =\frac{(-1)^n\sqrt{\lambda_n}}2\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
The projections onto these two-dimensional subspaces commute with the
resolvents, so the operators
in \eqref{graph} restrict to the corresponding matrix functions on each
of these subspaces. Cancelling the invertible matrix $\e^{-\varepsilon A_n}$
in each coordinate shows that the image under $m(A)$ must be given by
the displayed matrices. Conversely, if this image is square summable, the
equations in the individual coordinates give \eqref{graph} in
$\ell^2\oplus\ell^2$. Consequently
\[
 \D(m(A))=\ell^2\oplus\D(\Lambda^{1/2}),\qquad
 m(A)(x,y)=\Bigl(\bigl(\tfrac12(-1)^n\sqrt{\lambda_n}\,y_n\bigr)_{n\ge1},0\Bigr).
\]
In particular $m(A)$ is unbounded. Moreover $P_R(A)(x,0)=(P_R(\Lambda)x,0)$.
Since $\lambda_{n+1}/\lambda_n\to1$, Theorem~\ref{thm:secttrunc} applied to
$\Lambda$ gives an $x\in\D(\Lambda^\infty)$ with unbounded truncations. Thus even a
vector in $\D(A^\infty)\cap\ker m(A)$ can have unbounded truncations.
\end{example}

\begin{example}[An entire symbol of infinite order]\label{ex:infinite}
For the symbol
\[
         m(z)=\cos\sqrt z+\exp(\e^{-z})
\]
we have $\tau_+(B)=0$, although $m$ has infinite order, as is seen on
the negative real axis. Indeed, the first summand has order one half.
For the second, expansion in exponentials as in Example~\ref{ex:inverse}
gives the Borel transform
\[
  B_2(s)=\sum_{n\ge0}\frac{J_0(2\sqrt{ns})}{n!}.
\]
The two power series can be interchanged since replacing all terms
of the Bessel series by their absolute values gives a sum bounded by
$\exp(2\sqrt{n|s|})$. Thus $|B_2(s)|\le\e$ for $s\ge0$. Heat
regularisation therefore applies for every $\varepsilon>0$. On the other
hand, for the Dirichlet Laplacian on $(0,1)$ the second summand contributes
truncations of norm at most $\e$ by the spectral theorem. The unbounded
truncations of the cosine on the vector $f\in\D(A^\infty)$ of
Example~\ref{ex:cos} persist after addition of the second summand.
\end{example}

\subsection{The domain of convergence in \texorpdfstring{$\D(A^\ell)$}{a power domain}}\label{sec:endpoint}
Suppose that $|B(s)|\le C(1+s)^\ell$ for $s\ge0$, with $\ell$ a
nonnegative integer. The proof of Theorem~\ref{thm:secttrunc} gives
absolute convergence at the lower endpoint of the Calder\'on integral
for $x\in\D(A^{\ell+1})$. For $x\in\D(A^\ell)$ the same argument gives
only an $O(1/s)$ bound in the variable $s=1/t$. To handle this
borderline case we split $x$ as
\[
           x=S(R)x+(I-S(R))x .
\]
The first term makes a small contribution to the integral up to $R$.
For the second, the difference of two translates of the semigroup
gives an extra power of decay in the integral from $R$ to infinity.

\begin{corollary}\label{cor:endpoint}
Suppose that $\tau_+(B)=0$. For any $x\in X$, if $P_{R_n}(A)x$
converges weakly to $u$ along a single sequence $R_n\to\infty$,
then $x\in\D(m(A))$ and $u=m(A)x$.

If $|B(s)|\le C(1+s)^\ell$ for $s\ge0$ and some integer $\ell\ge0$,
then, with $A^0=I$,
\[
 \bigl\{x\in\D(A^\ell):\lim_{R\to\infty}P_R(A)x\ \text{exists in }X\bigr\}
        =\D(A^\ell)\cap\D(m(A)).
\]
On this domain the limit equals $m(A)x$. Neither assertion requires
the gap condition.
\end{corollary}
\begin{proof}
Since $\tau_+(B)=0$, Theorem~\ref{thm:sect} applies for every
$\varepsilon>0$. If $P_{R_n}(A)x\to u$ weakly, then
\[
  \e^{-\varepsilon A}P_{R_n}(A)x
      =P_{R_n}(A)\e^{-\varepsilon A}x\to\Theta_\varepsilon x
\]
in norm. Hence $\e^{-\varepsilon A}u=\Theta_\varepsilon x$ and
\eqref{graph} gives $x\in\D(m(A))$ and $u=m(A)x$.

The polynomial bound on $B$ implies $\tau_+(B)=0$, so the inclusion
from left to right follows. For the converse, let
$x\in\D(A^\ell)\cap\D(m(A))$ and put $y=m(A)x$.
For $R\ge1$ set
\[
   \eta_R=\max_{j=1,2}\ \sup_{u\ge R}u^{\ell+j}\|A^{-j}S(u)x\|.
\]
Since $A^{-j}S(u)x=A^{-(\ell+j)}S(u)A^\ell x$, we have
$\eta_R\to0$ by \eqref{decayS}. By the semigroup law,
\[
   P_R(A)S(R)x=\int_0^R B(s)A^{-1}S(s+R)x\dd s .
\]
The norm of the integrand is at most $2^\ell C\eta_R/R$ for
$0\le s\le R$, so $\|P_R(A)S(R)x\|\le 2^\ell C\eta_R$.

For the second term we integrate the derivative of
$t\mapsto A^{-1}S(s+t)x$. By analyticity and \eqref{dS}, for $T>R$
this gives
\begin{equation}\label{eq:shift}
 \bigl(P_T(A)-P_R(A)\bigr)(I-S(R))x
 =\int_R^T B(s)\int_0^R A^{-2}S(s+t)x\dd t\dd s .
\end{equation}
For $s\ge R$ the norm of the inner integral is at most
$R\eta_R s^{-\ell-2}$. The right-hand side therefore converges
absolutely as $T\to\infty$, with norm bounded by
\[
    2^\ell C R\eta_R\int_R^\infty s^{-2}\dd s=2^\ell C\eta_R .
\]

It remains to identify $v_R=\lim_{T\to\infty}P_T(A)(I-S(R))x$.
By \eqref{PRsect}, $S(R)$ commutes with $P_T(A)$. It also commutes
with $\e^{-\varepsilon A}$. Indeed, by \eqref{pS} and \eqref{semimodule},
$\e^{-\varepsilon A}$ commutes with $A^{-1}S(s)$ for $s>0$. Hence
\eqref{dS} shows that the commutator of $\e^{-\varepsilon A}$ and
$S(s)$ has zero derivative for $s>0$, and it vanishes at zero by
strong continuity. Thus Theorem~\ref{thm:sect} and \eqref{graph} give
\[
 \e^{-\varepsilon A}v_R
   =(I-S(R))\Theta_\varepsilon x
   =\e^{-\varepsilon A}(I-S(R))y .
\]
By injectivity, $v_R=(I-S(R))y$. Combining \eqref{eq:shift} with
the estimate for $P_R(A)S(R)x$ we obtain
\[
   \|P_R(A)x-y\|\le 2^{\ell+1}C\eta_R+\|S(R)y\|\to0
\]
by \eqref{decayS}.
\end{proof}

The following example shows that $\ell+1$ in Theorem~\ref{thm:secttrunc}
is the smallest integer power on whose domain the growth bound alone
guarantees convergence for every $A$.

\begin{example}[Sharpness on $c_0$]\label{ex:integer}
For every integer $\ell\ge0$ there are a symbol with
$|B(s)|\le C(1+s)^\ell$ and a sectorial operator of angle zero such that
\[
    \sup_{R>0}\|P_R(A)x\|=\infty\qquad\text{for some }x\in\D(A^\ell).
\]
We arrange for $m(q^n)/q^{n\ell}$ to have an alternating component
and use a basis for which changing alternate signs can destroy convergence.

For $\beta>0$ put
\[
  c_\beta=\int_0^\infty\e^{-u}u^{-\ii\beta}\dd u=\Gamma(1-\ii\beta).
\]
This number is nonzero, since the Gamma function has no zeroes. Put
\[
  g(z)=\int_0^1(1-\e^{-tz})t^{-1-\ii\beta}\dd t,\qquad
  m(z)=z^\ell g(z).
\]
Expansion of the exponential shows that $g$ is entire and that its
Borel transform is
\[
 B_g(s)=\int_0^1\bigl(1-J_0(2\sqrt{ts})\bigr)t^{-1-\ii\beta}\dd t .
\]
Indeed, both series may be integrated term by term, since on compact
sets the sums of the absolute values of the nonconstant terms are
$O(t)$ for $0<t\le1$. For $s\ge1$ we have
\[
 B_g(s)=s^{\ii\beta}\int_0^s
          \bigl(1-J_0(2\sqrt u)\bigr)u^{-1-\ii\beta}\dd u .
\]
Here $1-J_0(2\sqrt u)=O(u)$ at zero, $\int_1^s u^{-1-\ii\beta}\dd u$
is bounded, and $J_0(2\sqrt u)=O(u^{-1/4})$ at infinity as in
Example~\ref{ex:inverse}. Thus $B_g$ is bounded on $[0,\infty)$.
As multiplication by $z$ integrates the Borel transform from zero,
$\ell$ iterations give the required bound on $B$.

On the other hand, integrating by parts gives, for $\lambda\to+\infty$,
\begin{align*}
 g(\lambda)
   &=\frac{1}{\ii\beta}\Bigl(\lambda^{\ii\beta}
         \int_0^\lambda\e^{-u}u^{-\ii\beta}\dd u-1+\e^{-\lambda}\Bigr)\\
   &=\frac{c_\beta\lambda^{\ii\beta}-1}{\ii\beta}+O_\beta(\e^{-\lambda}).
\end{align*}
Taking $q=\e^{\pi/\beta}$ gives $(q^n)^{\ii\beta}=(-1)^n$.

Let $e_n$ be the unit vectors of $c_0$ and put $b_n=e_1+\cdots+e_n$.
These vectors form a Schauder basis of $c_0$, the summing basis, since
for $v\in c_0$ we have
\[
   \Pi_N v:=\sum_{n=1}^N(v_n-v_{n+1})b_n
     =(v_1-v_{N+1},\ldots,v_N-v_{N+1},0,\ldots)\longrightarrow v.
\]
Thus $\|\Pi_N\|\le2$. For a scalar sequence $(d_n)$ of bounded variation
tending to zero, the series
\[
       T_d=\sum_{n\ge1}(d_n-d_{n+1})\Pi_n,\qquad
       \|T_d\|\le 2\sum_{n\ge1}|d_n-d_{n+1}|,
\]
converges in operator norm and $T_db_j=d_jb_j$ by telescoping. Thus
$T_d$ is the diagonal operator with respect to the basis $(b_n)_{n\ge1}$
with entries $d_n$. In particular, the diagonal operator with entries
$q^{-n}$ is bounded, injective and has dense range. Its inverse $A$
satisfies $Ab_n=q^nb_n$.

For $z\notin\{q^n:n\ge1\}$ the sequence $((z-q^n)^{-1})_{n\ge1}$
has bounded variation and tends to zero. The corresponding diagonal
operator $Q_z$ satisfies $Q_z=A^{-1}(zQ_z-I)$, as is seen on the basis.
Thus $Q_z c_0\subseteq\D(A)$ and $(zI-A)Q_z=I$. Injectivity of $zI-A$
follows by taking coefficients. Hence $\sigma(A)=\{q^n:n\ge1\}$.
For $z\ne0$ with $|\arg z|\ge\theta>0$,
\[
 \|zR(z,A)\|\le 2\int_0^\infty \frac{|z|}{|z-r|^2}\dd r
                \le\frac{2}{\sin^2(\theta/2)},
\]
since $|z-r|\ge(|z|+r)\sin(\theta/2)$. This proves sectoriality of angle
zero.

Finally, $y=\sum_{n\ge1}(-1)^n b_n/n$ converges in $c_0$ by the alternating
series estimate on each tail. Put $x=A^{-\ell}y\in\D(A^\ell)$. By
\eqref{PRsect}, \mbox{$P_R(A)b_n=P_R(q^n)b_n$}.

Suppose that $\sup_R\|P_R(A)x\|\le M$. The functional
$v\mapsto v_1-v_{N+1}$ takes the value one on $b_1,\ldots,b_N$
and vanishes on all subsequent basis vectors. Applying it to
$P_R(A)x$ and letting $R\to\infty$ therefore gives
\[
 2M\ge\Bigl|\sum_{n=1}^N\frac{(-1)^n}{n}\,g(q^n)\Bigr|
     =\frac{|c_\beta|}{\beta}\sum_{n=1}^N\frac1n+O_\beta(1),
\]
since $q^{-n\ell}m(q^n)=g(q^n)$. This contradiction proves the assertion.
By Corollary~\ref{cor:endpoint}, $x\notin\D(m(A))$.
\end{example}

\section{Selfadjoint operators}\label{sec:hilbert}

In this section we specialise to Hilbert space, where the spectral theorem
allows us to make the results of Section~\ref{sec:unbounded} more precise.

\subsection{The spectral calculus}\label{sec:spectral}
Throughout this section $A$ is a positive injective selfadjoint operator in
a complex Hilbert space $H$, with spectral measure $E$ on $\Sigma_0$.
For Borel sets $U\subseteq\Sigma_0$ put
\[
   \mu_{h,h'}(U)=\iprod{E(U)h}{h'},\qquad
   \mu_h=\mu_{h,h}\qquad(h,h'\in H).
\]
For a Borel function $F$ on $\Sigma_0$ the operator $F(A)$ is given by
\begin{equation}\label{calculus}
 \D(F(A))=\Bigl\{h\in H:\int_0^\infty|F|^2\dd\mu_h<\infty\Bigr\},\qquad
 \|F(A)h\|^2=\int_0^\infty|F|^2\dd\mu_h .
\end{equation}
For bounded $F$ the spectral theorem gives
\[
  \|F(A)\|=\|F\|_{L^\infty(E)}
          \le\sup_{\xi>0}|F(\xi)|.
\]
Since $\operatorname{supp}E=\sigma(A)\setminus\{0\}$ in $\Sigma_0$,
for bounded continuous $F$ we obtain
\[
   \|F(A)\|=\sup_{\lambda\in\sigma(A)\setminus\{0\}}|F(\lambda)| .
\]
We shall use dominated convergence in the following form. If $F_n\to F$
pointwise on $\Sigma_0$ and $|F_n|\le G$ for all $n$, then
\begin{equation}\label{DC}
 F_n(A)h\to F(A)h\qquad(h\in\D(G(A))).
\end{equation}
Indeed,
\[
   \|F_n(A)h-F(A)h\|^2=\int_0^\infty|F_n-F|^2\dd\mu_h,
\]
and the integrand is dominated by $4G^2$.

The operator $A$ is sectorial of angle zero and has dense range, since
\[
 \|R(z,A)\|\le\frac1{\operatorname{dist}(z,[0,\infty))}
       \quad(z\notin[0,\infty)),\qquad
 (\operatorname{ran}A)^\perp=\ker A=\{0\}.
\]

The Dunford calculus of Section~\ref{sec:unbounded} agrees with the
spectral calculus. To see this, let $g\in H^1(\Sigma_\theta)$. We insert
the spectral representation
\[
   R(z,A)=\int_0^\infty\frac{1}{z-\xi}\dd E(\xi)
\]
of the resolvent in the Dunford integral, interchange the two integrals by
Fubini's theorem, and apply Cauchy's formula. This gives
$g(A)=\int_0^\infty g\dd E$, which is the operator given by
\eqref{calculus}. The operators $\e^{-\varepsilon A}$ of the
semigroup generated by $-A$ are also given by \eqref{calculus}, with
$F=e_\varepsilon$. Here the preceding argument does not apply, since
$e_\varepsilon\notin H^1(\Sigma_\theta)$. Instead we use that, by the
spectral theorem, the operators $e_\varepsilon(A)$ form a strongly
continuous contraction semigroup with generator $-A$. In particular,
whenever $\tau_+(B)=0$ we have,
in the sense of \eqref{calculus},
\[
   \Theta_\varepsilon=(me_\varepsilon)(A)\qquad(\varepsilon>0).
\]
It follows that the operator $m(A)$ of Section~\ref{sec:sectorial} is the
one given by \eqref{calculus}. To see this, let $h,y\in H$. If $h$ belongs
to the domain in \eqref{calculus} and $y=m(A)h$, then
$\e^{-\varepsilon A}y=(me_\varepsilon)(A)h=\Theta_\varepsilon h$, which is
\eqref{graph}. Conversely, suppose that \eqref{graph} holds, that is,
$e_\varepsilon(A)y=(me_\varepsilon)(A)h$. For $L>0$ we apply the bounded
operator $(e_\varepsilon^{-1}\mathbf 1_{(0,L]})(A)$ to both sides. This gives
\[
   E((0,L])y=(m\mathbf 1_{(0,L]})(A)h,\qquad\text{and hence}\qquad
   \int_{(0,L]}|m|^2\dd\mu_h=\|E((0,L])y\|^2\le\|y\|^2 .
\]
Letting $L\to\infty$ we see that $h$ belongs to the domain in
\eqref{calculus}, and that
$m(A)h=\lim_{L\to\infty}(m\mathbf 1_{(0,L]})(A)h=y$. In this section
$m(A)$ is defined by \eqref{calculus} for every entire function $m$.

On $\Sigma_0$ the bounds of Lemma~\ref{lem:borel} read
\[
 \int_0^\infty|W(t)|p(t\xi)\dt\le m^*(\xi),\qquad
 |P_R(\xi)|\le\min\Bigl\{m^*(\xi),\,\sup_{0\le s\le R}|B(s)|\Bigr\}
 \qquad(\xi>0).
\]
For $0<a<b<\infty$ put
\[
   P_{a,b}(\xi)=\int_a^b W(t)p(t\xi)\dt\qquad(\xi>0).
\]
Since $0\le p\le1/\e$ on $\Sigma_0$, the function $t\mapsto p(tA)h$ is
bounded, and it is continuous by \eqref{DC}. The complex measure
$\mu_{h,h'}$ has finite total variation. Since $W$ is bounded on
$(a,b)$, Fubini's theorem gives
\[
   \Bigl(\int_a^bW(t)p(tA)h\dt\,\Big|\,h'\Bigr)
   =\int_a^bW(t)\int_0^\infty p(t\xi)\dd\mu_{h,h'}(\xi)\dt
   =\int_0^\infty P_{a,b}(\xi)\dd\mu_{h,h'}(\xi),
\]
and the right-hand side equals $\iprod{P_{a,b}(A)h}{h'}$. Hence
\begin{equation}\label{finite}
 \int_a^b W(t)p(tA)h\dt=P_{a,b}(A)h\qquad(h\in H).
\end{equation}
Again the upper endpoint causes no difficulty. By the substitution $s=1/t$, for
$b\ge1$ and $\xi>0$,
\[
 \Bigl|\int_b^\infty W(t)p(t\xi)\dt\Bigr|
 =\Bigl|\frac1\xi\int_0^{1/b}B(s)\e^{-s/\xi}\dd s\Bigr|
 \le\sup_{0\le s\le1}|B(s)|\,\bigl(1-\e^{-1/(b\xi)}\bigr),
\]
which is bounded and tends to zero as $b\to\infty$. By \eqref{DC},
\[
   \lim_{b\to\infty}\int_{1/R}^b W(t)p(tA)h\dt=P_R(A)h\qquad(h\in H),
\]
uniformly in $R\ge R_0$ for every $R_0>0$, where $P_R(A)$ is now defined by \eqref{calculus}. This
agrees with \eqref{PRsect}, because the operators $p(tA)$ are the same in
both calculi. By Lemma~\ref{lem:borel}\,(3),
\begin{equation}\label{PRnorm}
 \|P_R(A)\|\le\sup_{0\le s\le R}|B(s)| .
\end{equation}

\subsection{Regularisation}
On $E((0,L])H$ the bound $|P_R|\le m^*$ and \eqref{DC} give
$P_R(A)h\to m(A)h$. In general, however,
\[
 \int_0^\infty|m|^2\dd\mu_h<\infty
     \quad\not\Longrightarrow\quad
 \int_0^\infty(m^*)^2\dd\mu_h<\infty .
\]
To control $m^*$ we can use any bounded function of $A$ satisfying
the conditions below.

\begin{theorem}[Regularisation]\label{thm:reg}
Let $m$ be entire and let $r_\varepsilon:(0,\infty)\to[0,1]$ be
Borel functions satisfying
\[
  \lim_{\varepsilon\downarrow0}r_\varepsilon(\xi)=1\quad(\xi>0),\qquad
  \sup_{\xi>0}m^*(\xi)r_\varepsilon(\xi)<\infty\quad(\varepsilon>0).
\]
Then for all $\varepsilon>0$ and $h\in H$ the improper integral
\[
  I_\varepsilon h=\int_0^\infty W(t)p(tA)r_\varepsilon(A)h\dt
\]
converges in $H$, and $I_\varepsilon h=(mr_\varepsilon)(A)h$. Moreover, for
$h\in H$ the following assertions are equivalent:
\begin{enumerate}
\item[\rm(1)] $h\in\D(m(A))$;
\item[\rm(2)] $\lim_{\varepsilon\downarrow0}I_\varepsilon h$ exists in $H$;
\item[\rm(3)] $\liminf_{\varepsilon\downarrow0}\|I_\varepsilon h\|<\infty$.
\end{enumerate}
In this case $m(A)h=\lim_{\varepsilon\downarrow0}I_\varepsilon h$.
The same conclusions hold for the heat regulariser
$r_\varepsilon(\xi)=\e^{-\varepsilon\xi}$ whenever $\tau_+(B)=0$. In particular,
\[
 m(A)h=\lim_{\varepsilon\downarrow0}\int_0^\infty
        W(t)p(tA)\e^{-\varepsilon A}h\dt \qquad(h\in\D(m(A))).
\]
\end{theorem}
\begin{proof}
By \eqref{finite} applied to $r_\varepsilon(A)h$, the integral over
$(a,b)$ equals $(P_{a,b}r_\varepsilon)(A)h$. By
Lemma~\ref{lem:borel}\,(1) we have $|P_{a,b}(\xi)|\le m^*(\xi)$ and
$P_{a,b}(\xi)\to m(\xi)$ as $a\downarrow0$ and $b\to\infty$. The functions
$P_{a,b}r_\varepsilon$ are therefore bounded by the supremum in the
hypothesis on $r_\varepsilon$ and converge pointwise to $mr_\varepsilon$.
By \eqref{DC} the improper integral converges to $(mr_\varepsilon)(A)h$.

For the equivalences we note that, by what has just been proved and
\eqref{calculus},
$\|I_\varepsilon h\|^2=\int_0^\infty|m|^2r_\varepsilon^2\dd\mu_h$.
If $h\in\D(m(A))$, then
\[
 \|I_\varepsilon h-m(A)h\|^2=\int_0^\infty|m|^2(1-r_\varepsilon)^2\dd\mu_h
 \to0
\]
by dominated convergence. Thus (1) implies (2) and the identity for
$m(A)h$, and (2) trivially implies (3). If (3) holds, choose
$\varepsilon_n\downarrow0$ along which the norms are bounded. Fatou's lemma
gives
\[
 \int_0^\infty|m|^2\dd\mu_h\le\liminf_{n\to\infty}
   \int_0^\infty|m|^2r_{\varepsilon_n}^2\dd\mu_h<\infty,
\]
which is (1).

If $\tau_+(B)=0$, Theorem~\ref{thm:sect} and Section~\ref{sec:spectral}
give $I_\varepsilon h=(me_\varepsilon)(A)h$ for every $h\in H$.
The same argument now gives the equivalences. When $m$ has exponential
type zero, the heat regulariser also satisfies the second condition
on $r_\varepsilon$ in the theorem, by Lemma~\ref{lem:borel}\,(4).
\end{proof}

\begin{remark}\label{rem:reg}
(i) Weak convergence along a sequence $\varepsilon_n\downarrow0$ implies
(3) by the uniform boundedness principle, and therefore already identifies
the domain.

(ii) Let $k\ge1$ and suppose that for every $\varepsilon>0$ there is a
constant $C_\varepsilon$ such that
\[
   m^*(\xi)\le C_\varepsilon\exp(\varepsilon\xi^k)\qquad(\xi>0).
\]
Then the theorem applies with
\[
   r_\varepsilon(\xi)=\exp(-\varepsilon\xi^k).
\]
For example, if $m$ has finite exponential type, then
$m^*(\xi)\le C\e^{c\xi}$ for some constants $C$ and $c$ by
Lemma~\ref{lem:borel}\,(4), so the Gaussian regulariser
$\e^{-\varepsilon A^2}$ is admissible. With spectral cutoffs
$r_\varepsilon=\mathbf 1_{(0,1/\varepsilon]}$ we can dispense with the
growth assumption altogether, since $m^*$ is bounded on bounded intervals
for every entire $m$.

(iii) Suppose that $(e_n)$ is an orthonormal basis of $H$ such that
\[
   Ae_n=\lambda_n e_n,\qquad
   \sum_n m^*(\lambda_n)r_\varepsilon(\lambda_n)<\infty .
\]
Bounding the norm of the diagonal operator $p(tA)r_\varepsilon(A)$ by the
sum of its entries and applying Lemma~\ref{lem:borel}\,(1), we obtain
\[
 \int_0^\infty|W(t)|\,\|p(tA)r_\varepsilon(A)\|\dt
 \le\sum_n r_\varepsilon(\lambda_n)m^*(\lambda_n)<\infty .
\]
Thus $I_\varepsilon$ is an absolutely convergent integral in operator norm.
For the heat regulariser and $m$ of exponential type zero this is the case
whenever $\e^{-\varepsilon A}$ is of trace class for every $\varepsilon>0$,
because then
$\sum_nm^*(\lambda_n)\e^{-\varepsilon\lambda_n}
\le C\sum_n\e^{-\varepsilon\lambda_n/2}$ by Lemma~\ref{lem:borel}\,(4).

(iv) For $0<\theta<\pi/2$ and $\tau_+(B)=0$, the functions
\[
   z\mapsto\e^{-\varepsilon z}\qquad\text{and}\qquad
   z\mapsto\e^{-\varepsilon z}m(z)
\]
are bounded and holomorphic on $\Sigma_\theta$, by the estimate
of Section~\ref{sec:sectorial} on a slightly larger sector and
Section~\ref{sec:calculus}. By \cite[Theorem~7.1]{WC}
each of them is represented by a Calder\'on formula with a bounded
weight. The kernel in this representation is not $p$, but a kernel
depending only on $\theta$. The resulting operators are
$\e^{-\varepsilon A}$ and $\Theta_\varepsilon$, respectively. By
\eqref{graph},
\[
  m(A)=(\e^{-\varepsilon A})^{-1}\Theta_\varepsilon,\qquad
  \D(m(A))=\{h\in H:\Theta_\varepsilon h\in\e^{-\varepsilon A}H\}.
\]
The order of the factors matters for the domain. For instance, for $m=1$
the product $\Theta_\varepsilon(\e^{-\varepsilon A})^{-1}$ is the
identity on $\e^{-\varepsilon A}H$, a proper subspace of $H$ if $A$ is
unbounded.
The heat-regularised formula of Theorem~\ref{thm:reg} recovers $m(A)$
by passing to the limit as $\varepsilon\downarrow0$.
\end{remark}

\subsection{Truncation}
For $h\in E((0,L])H$ the truncated integrals $P_R(A)h$ converge to
$m(A)h$. The union of these spectral subspaces is a core for $m(A)$.
In studying convergence on the full domain we shall use the spectral
hypothesis of Theorem~\ref{thm:secttrunc}, which here takes the form
\begin{equation}\label{G}
 \sigma(A)\cap[r,\kappa r^b]\ne\emptyset\quad(r\ge r_0)
 \quad\text{for some }b\ge1,\ \kappa>1,\ r_0\ge1.
\end{equation}

\begin{theorem}[Truncation]\label{thm:trunc}
Let $m$ be an entire function and let $P_R$ be as in Lemma~\ref{lem:borel}\,(3).
\begin{enumerate}
\item[\rm(1)] If $m$ is a polynomial, then
$\lim_{R\to\infty}P_R(A)h=m(A)h$ for every $h\in\D(m(A))$.
\item[\rm(2)] Suppose that $m$ is transcendental of exponential type zero
and that $\sigma(A)$ satisfies \eqref{G}. Then there exists a vector
$h\in\D(A^\infty)$ such that
\[
     \limsup_{R\to\infty}\|P_R(A)h\|=\infty .
\]
For transcendental $m$ of order less than one the same conclusion
holds whenever $\sigma(A)$ is unbounded.

Independently of these hypotheses, if for some $C>0$ and some integer
$k\ge0$,
\[
  |m(\lambda)|\le C(1+\lambda)^k\qquad(\lambda\in\sigma(A)),
\]
then $\D(A^k)\subseteq\D(m(A))$. Thus, under this bound, the vector
$h$ in either divergence assertion belongs to $\D(m(A))$.
\end{enumerate}
\end{theorem}
\begin{proof}
(1): Let $k$ be the degree of $m$. We may assume $k\ge1$. There is a
constant $C$ with $m^*(\xi)\le C(1+\xi^k)$ for $\xi>0$. Since
$|m(\xi)|\ge\half|a_k|\xi^k$ for all sufficiently large $\xi$, there is a
constant $C'$ with $1+\xi^k\le C'(1+|m(\xi)|)$ for $\xi>0$. Thus
\[
   m^*\le CC'(1+|m|)\qquad\text{on }\Sigma_0,
\]
and $h\in\D(m(A))$ implies $h\in\D(m^*(A))$. By
Lemma~\ref{lem:borel}\,(3) we have $|P_R|\le m^*$ and $P_R\to m$ pointwise
on $\Sigma_0$ as $R\to\infty$. The assertion follows from \eqref{DC} with
$G=m^*$.

(2): A positive injective selfadjoint operator is sectorial of angle zero,
with dense domain and dense range. For such an operator \eqref{G} is the
gap condition in Theorem~\ref{thm:secttrunc}, and by
Section~\ref{sec:spectral} the operators $P_R(A)$ defined by
\eqref{calculus} are those of Section~\ref{sec:sectorial}. Both
divergence assertions therefore follow from Theorem~\ref{thm:secttrunc}.
For the domain inclusion suppose that $|m(\lambda)|\le C(1+\lambda)^k$ for all
$\lambda\in\sigma(A)$. Since the measures $\mu_h$ are carried by
$\sigma(A)$, we have
\[
   \int_0^\infty|m|^2\dd\mu_h\le C^2\int_0^\infty(1+\xi)^{2k}\dd\mu_h(\xi)
   \qquad(h\in H).
\]
By \eqref{calculus} this gives $\D(A^k)\subseteq\D(m(A))$, and in
particular $\D(A^\infty)\subseteq\D(m(A))$.
\end{proof}

For a positive selfadjoint operator the domain condition in
Corollary~\ref{cor:endpoint} is automatic on $\D(A^\ell)$. Indeed, if
$|B(s)|\le C(1+s)^\ell$ for $s\ge0$, then
\[
 |m(\xi)|\le C\int_0^\infty(1+\xi u)^\ell\e^{-u}\dd u
           \le C'(1+\xi)^\ell\qquad(\xi>0).
\]
Thus $\D(A^\ell)\subseteq\D(m(A))$ and the truncations converge on all
of $\D(A^\ell)$. This also follows directly from \eqref{DC}, since the
same estimate holds for $P_R$ uniformly in $R$.

\begin{example}[Two averages of the wave propagator]\label{rem:sharp}
For symbols of order one, the distinction between zero and positive
exponential type is already visible in two averages of the cosine
operators of Example~\ref{ex:wave}. We first construct the symbol
\[
 c_j=\frac1{\sqrt j\log j}\quad(j\ge2),\qquad
 m(z)=\prod_{j=2}^{\infty}\cos^2(c_j\sqrt z).
\]
We shall show that $m$ has order one and exponential type zero, and that
$m(A)$ is a positive contraction with range in $\D(A^\infty)$.

Each factor is an entire function of $z$ and differs from one by
$O_K(c_j^2)$ on every compact set $K$. Since $\sum_{j\ge2}c_j^2<\infty$,
the product converges locally uniformly to an entire function with
$m(0)=1$. On $|z|=r$ the power series for the cosine gives
$|\cos(c_j\sqrt z)|\le\cosh(c_j\sqrt r)$. Using
$\log\cosh x\le\min\{x,x^2/2\}$ for $x\ge0$, we find
\[
 0\le\frac{\log\max_{|z|=r}|m(z)|}{r}
 \le\sum_{j\ge2}\min\bigl\{2c_j/\sqrt r,c_j^2\bigr\}\to0
 \qquad(r\to\infty)
\]
by dominated convergence. Thus $m$ has exponential type zero.

To determine its order, take $r\ge3$. For $j\ge\lceil r\rceil$ we have
$c_j\sqrt r\le1$. On $[0,1]$ the inequalities $\cosh x\ge1+x^2/2$ and
$\log(1+t)\ge t/(1+t)$ for $t\ge0$ give $\log\cosh x\ge x^2/3$.
On the same interval, integrating $\tan x\ge x$ gives
$\cos x\le\e^{-x^2/2}$. Since
\[
 \sum_{j\ge\lceil r\rceil}c_j^2\ge
 \int_{\lceil r\rceil}^\infty\frac{\dd t}{t(\log t)^2}
 =\frac1{\log\lceil r\rceil},
\]
the factors with $j\ge\lceil r\rceil$ alone give the estimates
\[
 \log m(-r)\ge\frac{2r}{3\log\lceil r\rceil},\qquad
 0\le m(r)\le\exp\Bigl(-\frac{r}{\log\lceil r\rceil}\Bigr).
\]
The first estimate excludes every order less than one, while the
second shows that $\xi^km(\xi)$ is bounded on $\Sigma_0$ for every
integer $k\ge0$.
As $0\le m(\xi)\le1$, the assertions about $m(A)$ now follow from
the spectral theorem. If $\sigma(A)$ satisfies \eqref{G},
Theorem~\ref{thm:trunc}\,(2) nevertheless gives an $h\in\D(A^\infty)$
for which the truncations are unbounded.

For the interpretation as an average, let $\epsilon_j,\epsilon'_j$,
$j\ge2$, be independent random variables taking the values $1$ and $-1$
with equal probabilities. The series
\[
 X=\sum_{j\ge2}c_j(\epsilon_j+\epsilon'_j)
\]
converges in $L^2$ and has variance $v=2\sum_{j\ge2}c_j^2$. The
characteristic function of each partial sum is the corresponding finite
product of squared cosines. Passing to the limit and comparing with a
centred Gaussian random variable $G$ of variance $v$ gives
\[
 \mathbb E\cos(X\sqrt\xi)=m(\xi),\qquad
 \mathbb E\cos(G\sqrt\xi)=\e^{-v\xi/2}\qquad(\xi>0).
\]
By the spectral theorem the same identities hold with $A$ in place of
$\xi$, the expectations being taken on each vector since the cosine
operators are contractions. For the Gaussian average the symbol has
positive exponential type and the truncations converge in operator
norm by Example~\ref{ex:inverse}.
\end{example}

The next result characterises the symbols for which the truncated integrals
converge on the whole domain of $m(A)$.

\begin{proposition}[When truncation converges on the domain]\label{prop:criterion}
For an entire function $m$ the following assertions are equivalent:
\begin{enumerate}
\item[\rm(1)] for every $h\in\D(m(A))$,
\[
   \lim_{R\to\infty}P_R(A)h=m(A)h;
\]
\item[\rm(2)] one has
\[
   \sup_{R>0}\ \sup_{\lambda\in\sigma(A)\setminus\{0\}}
        \frac{|P_R(\lambda)|}{1+|m(\lambda)|}<\infty .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
By \eqref{calculus}, for $h\in\D(m(A))$ the square of the graph norm is
\[
   \|h\|^2+\|m(A)h\|^2=\int_0^\infty(1+|m|^2)\dd\mu_h .
\]
Hence the norm $N_R$ of $P_R(A)$ as an operator from $\D(m(A))$, with the
graph norm, into $H$ equals the norm of the bounded operator
$\bigl(P_R(1+|m|^2)^{-1/2}\bigr)(A)$ on $H$, that is,
\[
   N_R=\sup_{\lambda\in\sigma(A)\setminus\{0\}}
        \frac{|P_R(\lambda)|}{(1+|m(\lambda)|^2)^{1/2}} .
\]
Since $(1+|m|^2)^{1/2}\le1+|m|\le\sqrt2\,(1+|m|^2)^{1/2}$, condition (2)
says that $\sup_{R>0}N_R<\infty$.

Suppose that (1) holds, and let $h\in\D(m(A))$. Then the vectors
$P_R(A)h$ are bounded for large $R$, and by \eqref{PRnorm} they are
bounded for $R$ in bounded intervals. The uniform boundedness principle on
the Hilbert space $\D(m(A))$ gives $\sup_{R>0}N_R<\infty$, which is (2).

Conversely, by (2) there is a constant $C$ such that
\[
   |P_R(\lambda)|\le C(1+|m(\lambda)|)
   \qquad(R>0,\ \lambda\in\sigma(A)\setminus\{0\}).
\]
For $h\in\D(m(A))$ the right-hand side belongs to $L^2(\mu_h)$.
Since $\mu_h$ is carried by $\sigma(A)\setminus\{0\}$ and
$P_R(\lambda)\to m(\lambda)$ there, (1) follows by dominated convergence.
\end{proof}

\begin{remark}\label{rem:criterion}
Condition (2) of Proposition~\ref{prop:criterion} holds for every
polynomial, by the estimate $|P_R|\le m^*\le CC'(1+|m|)$ in the proof of
Theorem~\ref{thm:trunc}\,(1). It also holds whenever the Taylor
coefficients of $m$ are nonnegative, since then
\[
   |P_R(\xi)|\le m^*(\xi)=m(\xi)\qquad(R>0,\ \xi>0)
\]
by Lemma~\ref{lem:borel}\,(3). An example of order one half is
\[
   m(z)=\cosh\sqrt z=\sum_{j\ge0}\frac{z^j}{(2j)!}.
\]
For this function the truncated integrals converge on all of $\D(m(A))$
for every $A$. To reconcile this with Theorem~\ref{thm:trunc}\,(2),
observe that when $\sigma(A)$ is unbounded, the vector $h\in\D(A^\infty)$
provided by that theorem has unbounded truncations and must therefore
lie outside $\D(m(A))$.

The truncated formula fails on the domain of $m(A)$ precisely when condition
(2) fails. Theorem~\ref{thm:trunc} shows that, when $\sigma(A)$ satisfies
\eqref{G}, this is the case for every transcendental symbol of exponential
type zero that is polynomially bounded on $\sigma(A)$. For such symbols
of order less than one the same holds whenever $\sigma(A)$ is unbounded.
\end{remark}

\begin{example}[Reflection and the zero operator]\label{ex:cos}
Let $A=-\Delta$, where $\Delta$ is the Dirichlet Laplacian on $L^2(0,1)$.
This operator has eigenfunctions $\sqrt2\sin(n\pi s)$ and eigenvalues
$\pi^2n^2$. Take
\[
   m(z)=\cos\sqrt z=\sum_{j\ge0}\frac{(-z)^j}{(2j)!}.
\]
This is an entire function of order one half, and $m(\pi^2n^2)=(-1)^n$.
Since $\sin(n\pi(1-s))=(-1)^{n+1}\sin(n\pi s)$, the operator
$f\mapsto-f(1-\cdot)$ multiplies the $n$th eigenfunction by $(-1)^n$, and
therefore
\[
   m(A)f(s)=-f(1-s)\qquad(f\in L^2(0,1)).
\]
The spectrum satisfies \eqref{G} with $b=1$ and $\kappa=4$, and Theorem~\ref{thm:trunc} gives a
function $f\in\D(A^\infty)$ for which the truncated integrals with weight
\[
   W(t)=\sum_{j\ge0}\frac{(-1)^j}{(2j)!\,j!}\,t^{-j}
\]
are unbounded in $L^2(0,1)$. In particular this weight is unbounded on
$(0,1)$, since by \eqref{PRnorm} a bounded weight would make the
operators $P_R(A)$ uniformly bounded.

At time two we have $\cos(2\sqrt A)=I$ since $\cos(2n\pi)=1$.
Thus the symbols $1$ and $\cos(2\sqrt z)$ represent the same operator,
yet their truncations behave quite differently. For the first symbol
the truncations $I-\e^{-RA^{-1}}$ converge strongly to $I$, whereas
for the second Theorem~\ref{thm:trunc}\,(2) gives unbounded truncations
on some vector in $\D(A^\infty)$. Subtracting the two representations
therefore gives a nonzero entire function
\[
 m_0(z)=\cos(2\sqrt z)-1,\qquad m_0(A)=0.
\]
Every heat-regularised integral for $m_0$ is zero, yet the ordinary
truncations are unbounded on that same vector. Thus even when the
operator and its domain are fixed, convergence of the truncations can
depend on the representing symbol.
\end{example}

\subsection{Positive truncations and ill-posed problems}
\label{sec:illposed}
By Theorem~\ref{thm:trunc} the truncated integrals cannot in general be
used to approximate $m(A)h$. Even positivity of $m(A)$ and the inclusion
$m(A)H\subseteq\D(A^\infty)$ do not suffice, by Example~\ref{rem:sharp}.
If the Borel transform $B$ is nonnegative on the positive ray, the
truncations increase with $R$. If $B$ is also
nondecreasing, its value at $R$ controls the amplification of errors
in the data. This is useful in ill-posed problems, where one seeks
bounded approximations to an unbounded solution operator with explicit
control of their norms \cite{EHN}.

Both conditions hold when the Taylor coefficients of $m$ are nonnegative,
but this is more than we need. For instance, for $m(z)=z-2z^2+2z^3$
we have $B(0)=0$ and $B'(s)=(1-s)^2$.

\begin{theorem}[Positive truncations]\label{thm:posreg}
Let $m$ be entire and suppose that its Borel transform $B$ is
nonnegative and nondecreasing on $[0,\infty)$. Let $P_R$ be as in
Lemma~\ref{lem:borel}\,(3).
\begin{enumerate}
\item[\rm(1)] For every $\xi>0$ the function $R\mapsto P_R(\xi)$ is
nondecreasing, and
\[
   0\le P_R(\xi)\le\min\{m(\xi),B(R)\},\qquad
   \lim_{R\to\infty}P_R(\xi)=m(\xi).
\]
In particular, the operators $P_R(A)$ are positive and nondecreasing in
$R$, and $\|P_R(A)\|\le B(R)$.
\item[\rm(2)] We have
\[
   \D(m(A))=\{h\in H:\sup_{R>0}\|P_R(A)h\|<\infty\},\qquad
   m(A)h=\lim_{R\to\infty}P_R(A)h .
\]
\item[\rm(3)] Let $h\in\D(m(A))$, let $\delta>0$, and let $h^\delta\in H$
satisfy $\|h^\delta-h\|\le\delta$. Then, for all $R>0$,
\[
   \|P_R(A)h^\delta-m(A)h\|\le B(R)\,\delta+\|(m-P_R)(A)h\| .
\]
Consequently, if $R(\delta)\to\infty$ and $B(R(\delta))\,\delta\to0$ as
$\delta\downarrow0$, then
$\lim_{\delta\downarrow0}P_{R(\delta)}(A)h^\delta=m(A)h$.
\item[\rm(4)] Let $\widetilde m$ be a Borel function on $\Sigma_0$ with $\widetilde m\ge1$
and $\lim_{\xi\to\infty}m(\xi)/\widetilde m(\xi)=0$, and put
\[
   \eta(R):=\sup_{\xi>0}\frac{m(\xi)-P_R(\xi)}{\widetilde m(\xi)} .
\]
Then $\lim_{R\to\infty}\eta(R)=0$, and for every $h\in\D(\widetilde m(A))$ we have
$h\in\D(m(A))$ and
\[
   \|(m-P_R)(A)h\|\le\eta(R)\,\|\widetilde m(A)h\| .
\]
\end{enumerate}
\end{theorem}
\begin{proof}
(1) By Lemma~\ref{lem:borel}\,(2) and (3),
\[
  P_R(\xi)=\frac1\xi\int_0^R B(s)\e^{-s/\xi}\dd s
       \uparrow m(\xi)\qquad(R\to\infty),
\]
since $B\ge0$. Bounding $B(s)$ by $B(R)$ in the integral gives
$P_R(\xi)\le B(R)(1-\e^{-R/\xi})\le B(R)$. The operator assertions
follow from the spectral theorem and the identity
$\iprod{P_R(A)h}{h}=\int_0^\infty P_R\dd\mu_h$.

(2) By (1) and monotone convergence,
\[
   \|P_R(A)h\|^2=\int_0^\infty P_R^2\dd\mu_h
   \uparrow\int_0^\infty m^2\dd\mu_h\qquad(R\to\infty).
\]
This proves the equivalence. If $h\in\D(m(A))$, then
$\|m(A)h-P_R(A)h\|^2=\int_0^\infty(m-P_R)^2\dd\mu_h$ tends to zero by
dominated convergence, since $0\le m-P_R\le m$.

(3) The estimate follows from
$P_R(A)h^\delta-m(A)h=P_R(A)(h^\delta-h)+(P_R-m)(A)h$ and the bound
$\|P_R(A)\|\le B(R)$ in (1). By (2) the term $\|(m-P_R)(A)h\|$ tends to zero
as $R\to\infty$, which gives the last assertion.

(4) With the substitution $s=\xi u$ we obtain
\[
   m(\xi)-P_R(\xi)
   =\frac1\xi\int_R^\infty B(s)\e^{-s/\xi}\dd s
   =\int_{R/\xi}^\infty B(\xi u)\e^{-u}\dd u .
\]
As $\xi$ increases, the lower limit decreases and the nonnegative
integrand is nondecreasing. Thus for every $R>0$ and $L>0$,
\[
   \sup_{0<\xi\le L}\bigl(m(\xi)-P_R(\xi)\bigr)=m(L)-P_R(L).
\]
Given $c>0$, choose $L$ such that $m\le c\,\widetilde m$ on $(L,\infty)$,
and then, using (1), choose $R_0>0$ such that $m(L)-P_R(L)\le c$ for all
$R\ge R_0$. For these $R$, since $\widetilde m\ge1$ and $0\le P_R\le m$,
\[
   \frac{m(\xi)-P_R(\xi)}{\widetilde m(\xi)}
   \le\begin{cases}
       m(L)-P_R(L)\le c,&0<\xi\le L,\\
       m(\xi)/\widetilde m(\xi)\le c,&\xi>L.
   \end{cases}
\]
Hence $\eta(R)\le c$ for $R\ge R_0$.
Moreover $m$ is bounded on $(0,L]$, so that $m\le C\widetilde m$ on $\Sigma_0$ and
$\D(\widetilde m(A))\subseteq\D(m(A))$. The estimate follows from
\eqref{calculus}.
\end{proof}

By \eqref{PRsect} the approximating operators are given by
\[
   P_R(A)h=a_0h-B(R)S(R)h+\int_0^RB'(s)S(s)h\dd s,
\]
where $(S(s))_{s\ge0}$ is the semigroup generated by $-A^{-1}$. If $A$ has
a bounded inverse, this is a norm continuous semigroup with a bounded
generator, and $P_R(A)h$ is obtained from $h$ by operations involving only
the bounded operator $A^{-1}$. In the simplest case $m(z)=z$, which
corresponds to the inversion of $A^{-1}$, we have $B(s)=s$, and an
elementary integration gives
\[
   P_R(\xi)=\mu\int_0^Rs\,\e^{-\mu s}\dd s
           =\frac{1-(1+R\mu)\e^{-R\mu}}{\mu},
   \qquad\text{where}\quad\mu=1/\xi .
\]
For comparison, in Showalter's method of asymptotic regularisation for
$Tx=y$, with $T$ bounded between Hilbert spaces, one solves
$v'(s)+T^*Tv(s)=T^*y$ with $v(0)=0$. At time $R$ this gives
\[
   v(R)=g_R(T^*T)T^*y,\qquad
   g_R(\mu)=\int_0^R\e^{-s\mu}\dd s=\frac{1-\e^{-R\mu}}{\mu}
   \qquad(\mu>0),
\]
with $g_R(0)=R$ \cite[(56)]{BDES}. Thus, with $\mu$ the spectral
variable of the normal operator $T^*T$, the two filter functions
$\mu\mapsto P_R(1/\mu)$ and $g_R$ are related by
$P_R(1/\mu)=g_R(\mu)-R\e^{-R\mu}$ for $\mu>0$.

\begin{example}[The Cauchy problem for the Laplace equation]
\label{ex:cauchy}
Let $\Omega$ be a bounded domain in $\R^d$ and let $A$ be the Dirichlet
Laplacian $-\Delta$ on $L^2(\Omega)$. This operator is positive, injective
and selfadjoint, and its inverse is bounded. For $Y>0$ consider the problem
\[
   u_{yy}+\Delta u=0\ \ \text{in }\Omega\times(0,Y),\qquad
   u=0\ \ \text{on }\partial\Omega\times(0,Y),\qquad
   u(\cdot,0)=f,\quad u_y(\cdot,0)=0 .
\]
The lateral boundary condition is understood in the sense of the
Dirichlet form with domain $H^1_0(\Omega)$. This is Hadamard's classical
example of an ill-posed problem. Choose an orthonormal basis $(f_n)_{n\ge1}$
of $L^2(\Omega)$ with $Af_n=\lambda_n f_n$, $\lambda_n>0$. The coefficients
$u_n(y)=\iprod{u(\cdot,y)}{f_n}$ of a solution satisfy
\[
   u_n''=\lambda_nu_n,\qquad u_n(0)=\iprod{f}{f_n},\qquad u_n'(0)=0,
\]
so that $u_n(y)=\cosh(y\sqrt{\lambda_n})\,\iprod{f}{f_n}$.
For $0<y\le Y$ the function $u(\cdot,y)=\cosh(y\sqrt A)f$ belongs to
$L^2(\Omega)$ precisely for
\[
  f\in\D(\cosh(y\sqrt A))=
  \Bigl\{g\in L^2(\Omega):
   \sum_{n\ge1}\cosh^2(y\sqrt{\lambda_n})|\iprod{g}{f_n}|^2<\infty\Bigr\}.
\]
In that case the same formula gives the solution up to height $y$. Indeed, at
every smaller height the exponential decay relative to the coefficients
at $y$ permits termwise differentiation, and continuity in $L^2$ at $y$
follows by dominated convergence. Existence at a greater height requires
the corresponding domain condition there. The symbol
\[
   m_y(z)=\cosh(y\sqrt z)=\sum_{j\ge0}\frac{y^{2j}}{(2j)!}\,z^j
\]
has nonnegative coefficients and order one half. Its Borel transform
admits a useful expression in terms of the Poisson probabilities
$\pi_p(j)=\e^{-p}p^j/j!$. Indeed, for $p=(y^2s/4)^{1/3}$,
\begin{equation}\label{poissonB}
 \e^{-3p}B_y(s)=\e^{-3p}\sum_{j\ge0}\frac{(y^2s)^j}{(2j)!\,j!}
   =\sum_{j\ge0}\pi_p(j)\pi_{2p}(2j)\le1 .
\end{equation}
Thus $B_y(s)\le\exp(3(y^2s/4)^{1/3})$ for $s\ge0$.
By Theorem~\ref{thm:posreg}, the truncated integrals $P_R(A)f$, which are
computed from the solution operator $A^{-1}$ of the Dirichlet problem for
the Poisson equation, converge to $u(\cdot,y)$ for every
$f\in\D(\cosh(y\sqrt A))$,
and their norms are nondecreasing in $R$.
For noisy data with $\|f^\delta-f\|\le\delta<1$, \eqref{poissonB} gives
\[
 R(\delta):=\frac4{y^2}\Bigl(\frac{\log(1/\delta)}6\Bigr)^3
 \quad\Longrightarrow\quad \delta B_y(R(\delta))\le\sqrt\delta .
\]
Since $R(\delta)\to\infty$, part (3) gives
$P_{R(\delta)}(A)f^\delta\to u(\cdot,y)$ in $L^2(\Omega)$ as $\delta\downarrow0$.

If the solution exists up to a height $Y>y$, applying part (4) of the
theorem with $\widetilde m(\xi)=m_Y(\xi)=\cosh(Y\sqrt\xi)$ gives an
explicit error bound. To derive it, suppose that
$\|u(\cdot,Y)\|=\|m_Y(A)f\|\le M$ and let $0<\delta<M$. Put
\[
 \gamma=(y/Y)^{2/3},\qquad \beta=3(R/4)^{1/3}.
\]
Write $P_{R,y}$ for the truncation corresponding to $m_y$. Since
$B_y\ge0$, splitting the exponential in the tail integral gives
\begin{align*}
 0\le m_y(\xi)-P_{R,y}(\xi)
 &=\frac1\xi\int_R^\infty B_y(s)\e^{-s/\xi}\dd s\\
 &\le \e^{-(1-\gamma)R/\xi}\frac1\xi\int_0^\infty B_y(s)\e^{-\gamma s/\xi}\dd s
 =\frac1\gamma\e^{-(1-\gamma)R/\xi}m_y(\xi/\gamma).
\end{align*}
The choice of $\gamma$ ensures that $y/\sqrt \gamma=\gamma Y$. Consequently
\[
 \frac{m_y(\xi)-P_{R,y}(\xi)}{m_Y(\xi)}
 \le\frac2\gamma\exp\bigl(-(1-\gamma)(R/\xi+Y\sqrt\xi)\bigr)
 \le\frac2\gamma\e^{-\beta(1-\gamma)Y^{2/3}},
\]
where the last inequality follows by minimising $R/\xi+Y\sqrt\xi$
at $\xi=(2R/Y)^{2/3}$. Combining this with $B_y(R)\le\e^{\beta y^{2/3}}$
and parts (3) and (4) of the theorem gives
\[
 \|P_{R,y}(A)f^\delta-u(\cdot,y)\|
 \le\delta\e^{\beta y^{2/3}}+\frac{2M}{\gamma}\e^{-\beta(1-\gamma)Y^{2/3}}.
\]
Taking $\beta Y^{2/3}=\log(M/\delta)$, or equivalently
$R=4\log^3(M/\delta)/(27Y^2)$, we obtain
\[
 \|P_{R,y}(A)f^\delta-u(\cdot,y)\|
 \le\Bigl(1+\frac2\gamma\Bigr)M^\gamma\delta^{1-\gamma},
 \qquad \gamma=(y/Y)^{2/3}.
\]
The choice of $R$ in this estimate uses the a priori bound at height
$Y$. The first choice gives convergence whenever the solution exists
at height $y$. The optimal choice of $R$ under the a priori bound, and
the corresponding error, are determined in
Theorem~\ref{thm:cauchyrate}.
\end{example}

\subsection{The error for noisy Cauchy data}\label{sec:sharpC}
For large $R$ the noise in Example~\ref{ex:cauchy} is amplified most
at larger eigenvalues than those at which the truncation error is
largest. This separation allows us to compute the leading constant in
the optimal error. It also explains why choosing the truncation parameter
after observing the data gives no asymptotic improvement.

Fix $0<y<Y$ and normalise the a priori bound at height $Y$ to $M=1$.
For each $0<\delta<1$ we allow the choice of $R$ to depend on the
observed datum $g=f+h$. In the terminology of regularisation theory
\cite{EHN}, a map $\mathcal R:L^2(\Omega)\to(0,\infty)$, which may
depend on $\delta$, is a \emph{parameter choice rule}. For such a rule
put
\[
 \mathcal E(\mathcal R,\delta):=
 \sup_{\substack{f\in\D(m_Y(A)),\ \|m_Y(A)f\|\le1\\ \|h\|\le\delta}}
  \|P_{\mathcal R(f+h),y}(A)(f+h)-m_y(A)f\|.
\]
This is the \emph{worst-case error} of the rule at noise level
$\delta$. We write $\mathcal E(R,\delta)$ for a constant choice
$\mathcal R(g)=R$. Thus each rule selects one truncation for the entire
datum.

\begin{theorem}\label{thm:cauchyrate}
Let $\Omega$ be any bounded domain in $\R^d$ and let $A$ be its
Dirichlet Laplacian. Let $0<y<Y$, let $m_y$, $m_Y$ and $P_{R,y}$ be as in
Example~\ref{ex:cauchy}, and let $\mathcal E$ be as defined above. Put $\gamma=(y/Y)^{2/3}$ and $L=\log(1/\delta)$. Then
\begin{equation}\label{sharpC}
 \inf_{\mathcal R}\mathcal E(\mathcal R,\delta)
 \sim \inf_{R>0}\mathcal E(R,\delta)
 \sim K_\gamma\delta^{1-\gamma}L^{\gamma-3/2}\qquad(\delta\downarrow0).
\end{equation}
The constant $K_\gamma$ is given by
\[
 \begin{aligned}
  c_\gamma&=(4\pi \gamma)^{-1/2},\qquad C_N=\frac{3c_\gamma}{\e \gamma},\qquad
       C_B=\frac{2c_\gamma}{1-\gamma},\\
  K_\gamma&=\min_{t\in\R}\Phi_\gamma(t),\qquad
  \Phi_\gamma(t)=\Bigl(C_N^2\e^{2\gamma t}+C_B^2\e^{-2(1-\gamma)t}\Bigr)^{1/2}.
 \end{aligned}
\]
An asymptotically optimal choice for sufficiently small $\delta$ is
\[
 R_*=\frac{4}{27Y^2}(L+\log L+t_*)^3,\qquad
 \e^{t_*}=\frac{2\e}{3}\sqrt{\frac{\gamma}{1-\gamma}} .
\]
\end{theorem}
\begin{proof}
We first determine the asymptotic behaviour of $B_y$. For independent
Poisson random variables $X$ and $Z$ of means $p$ and $2p$, respectively,
the sum in \eqref{poissonB} is the probability that $Z-2X=0$. Hence,
with $p=(y^2s/4)^{1/3}$, Fourier inversion gives
\[
 \e^{-3p}B_y(s)=\frac{1}{2\pi}\int_{-\pi}^\pi
  \exp\bigl(2p(\e^{\ii\theta}-1)+p(\e^{-2\ii\theta}-1)\bigr)\dd\theta
       \sim \frac{1}{\sqrt{12\pi p}}\qquad(p\to\infty).
\]
Indeed, on putting $\theta=w/\sqrt p$ the integrand tends to
$\e^{-3w^2}$ and is bounded in modulus by $\e^{-4w^2/\pi^2}$, since
$1-\cos\theta\ge 2\theta^2/\pi^2$ for $|\theta|\le\pi$.

\smallskip
\noindent\emph{The noise and the truncation error.}
For $\xi>0$ put
\[
 P(\xi)=P_{R,y}(\xi)=\frac1\xi\int_0^R B_y(s)\e^{-s/\xi}\dd s,
 \qquad Q(\xi)=\frac{m_y(\xi)-P(\xi)}{m_Y(\xi)} .
\]
We use the variables
\[
 v=3(Y^2s/4)^{1/3},\qquad u=3(Y^2R/4)^{1/3},\qquad
 q=\frac{3Y\sqrt\xi}{2v}.
\]
Thus $\dd s/\xi=q^{-2}\dd v$, $s/\xi=v/(3q^2)$ and
$Y\sqrt\xi=2vq/3$. Since $p=\gamma v/3$, we have proved that
\[
                   B_y(s)\sim c_\gamma v^{-1/2}\e^{\gamma v}\qquad(v\to\infty).
\]
We claim that as $u\to\infty$,
\begin{equation}\label{twomodes}
 \begin{aligned}
  \sup_{\xi>0} P(\xi)&\le(1+o(1))N_u,\qquad
        &N_u&=C_N u^{-3/2}\e^{\gamma u},\\
  \sup_{\xi>0} Q(\xi)&\le(1+o(1))H_u,
        &H_u&=C_B u^{-1/2}\e^{-(1-\gamma)u}.
 \end{aligned}
\end{equation}
For $P$ the contribution from $v\le1$ is uniformly bounded, since the
measure $\e^{-s/\xi}\dd s/\xi$ has mass one. For the remaining part use
\[
 \max_{q>0} q^{-2}\e^{-v/(3q^2)}=\frac{3}{\e v},\qquad
 \int_1^u v^{-3/2}\e^{\gamma v}\dd v\sim\frac1\gamma u^{-3/2}\e^{\gamma u}.
\]
For $Q$ we integrate over $v\ge u$ and divide by
$m_Y(\xi)\ge\half\e^{Y\sqrt\xi}$. With $D(q)=1/(3q^2)+2q/3$ we have
\[
 \sup_{q>0} q^{-2}\e^{-v(D(q)-1)}\to1\qquad(v\to\infty).
\]
Indeed, $D$ has a unique minimum of one at $q=1$ and tends to infinity
at both ends of $(0,\infty)$. Outside any neighbourhood of one the
expression tends uniformly to zero, since $q^{-2}\e^{1-D(q)}$ is
bounded. Near one we use continuity of $q^{-2}$. The second bound in
\eqref{twomodes} now follows from
\[
 \int_u^\infty v^{-1/2}\e^{-(1-\gamma)v}\dd v
           \sim\frac{1}{1-\gamma}u^{-1/2}\e^{-(1-\gamma)u}.
\]

\smallskip
\noindent\emph{The upper bound.}
To see how the two errors combine, observe that $r=y/Y=\gamma^{3/2}<\gamma$.
By Theorem~\ref{thm:posreg}, $0\le P\le m_y$, and hence
\[
 \begin{aligned}
   P(\xi)&\le\e^{ru}=o(N_u) &&\text{if }Y\sqrt\xi\le u,\\
   Q(\xi)&\le 2\e^{-(1-r)u}=o(H_u) &&\text{if }Y\sqrt\xi>u.
 \end{aligned}
\]
Together with \eqref{twomodes} this gives
$\sup_{\xi>0}P(\xi)Q(\xi)=o(N_uH_u)$. The error is
\[
             P(A)h-Q(A)m_Y(A)f .
\]
Since $P(A)$ and $Q(A)$ are commuting selfadjoint operators, the cross
term in the squared norm is bounded in absolute value by
$2\delta\|P(A)Q(A)\|=o(\delta N_uH_u)$. Thus
\[
       \mathcal E(R,\delta)^2\le(1+o(1))(\delta^2 N_u^2+H_u^2).
\]
To balance these terms put
\[
 u_0=L+\log L,\qquad u=u_0+t,\qquad T_\delta=\delta^{1-\gamma}L^{\gamma-3/2}.
\]
Uniformly for $t$ in compact intervals we have
\[
 \frac{\delta N_u}{T_\delta}\to C_N\e^{\gamma t},\qquad
 \frac{H_u}{T_\delta}\to C_B\e^{-(1-\gamma)t}\qquad(\delta\downarrow0).
\]
Differentiating $\Phi_\gamma^2$ gives the minimiser $t_*$ and hence
\[
    K_\gamma=\Phi_\gamma(t_*)=\Bigl(\frac{C_N}{\sqrt{1-\gamma}}\Bigr)^{1-\gamma}
                      \Bigl(\frac{C_B}{\sqrt \gamma}\Bigr)^\gamma .
\]
Taking $t=t_*$ proves the upper bound in \eqref{sharpC}.

\smallskip
\noindent\emph{A single datum for all rules.}
We need eigenvalues $\lambda$ for which $\sqrt\lambda$ is close to
prescribed values. For this purpose
choose $\chi\in C_c^\infty(\Omega)$ with $\|\chi\|_2=1$. The unit vectors
$w_k(x)=\chi(x)\e^{\ii kx_1}$ belong to $\D(A)$ and satisfy, for real
$k\ge1$,
\[
 \operatorname{dist}(k^2,\sigma(A))\le\|(A-k^2)w_k\|_2
    =\|-\Delta\chi-2\ii k\partial_1\chi\|_2\le C_\chi k .
\]
Since $A$ has compact resolvent, an eigenvalue $\lambda$ attains this
distance. Hence $|\sqrt\lambda-k|\le C_\chi$. No regularity of the
boundary is needed.

For each sufficiently small $\delta$ we can therefore choose eigenvalues
$\lambda_+$ and $\lambda_-$ with
\[
 \sqrt{\lambda_+}=\sqrt{\frac{4u_0^3}{27Y^2}}+O_\Omega(1),\qquad
 \sqrt{\lambda_-}=\frac{2u_0}{3Y}+O_\Omega(1).
\]
These eigenvalues are distinct and the choices are independent of $t$.
We claim that, uniformly for $t$ in any fixed compact interval,
\[
      P(\lambda_+)\sim N_u,\qquad Q(\lambda_-)\sim H_u
                                  \qquad(\delta\downarrow0).
\]
In view of \eqref{twomodes} it suffices to obtain lower bounds. Fix
$\tau>0$. For $\xi=\lambda_+$ and $u-\tau\le v\le u$ we have $q^2\sim v/3$
uniformly. Hence $q^{-2}\e^{-v/(3q^2)}\sim3/(\e v)$, and integration
over this interval gives
\[
           P(\lambda_+)\ge(1-\e^{-\gamma\tau}+o(1))N_u .
\]
For $\xi=\lambda_-$ and $u\le v\le u+\tau$ we have $q=1+O(1/u)$, so that
$v(D(q)-1)=O(1/u)$ since $D'(1)=0$. Using also
$m_Y(\lambda_-)\sim\half\e^{Y\sqrt{\lambda_-}}$, we obtain
\[
           Q(\lambda_-)\ge(1-\e^{-(1-\gamma)\tau}+o(1))H_u .
\]
Letting $\tau\to\infty$ proves the claim.

Take unit eigenvectors $e_+$ and $e_-$ for $\lambda_+$ and $\lambda_-$,
respectively, and set
\[
          f=\frac{e_-}{m_Y(\lambda_-)},\qquad h=\delta e_+,\qquad g=f+h.
\]
This pair satisfies the constraints in the definition of $\mathcal E$.
By orthogonality the squared error for the datum $g$, divided by
$T_\delta^2$, is
\[
 \frac{\delta^2 P(\lambda_+)^2+Q(\lambda_-)^2}{T_\delta^2}
       =\Phi_\gamma(t)^2+o(1)
\]
uniformly for $|t|\le J$, for any fixed $J>0$. Choose $J$ so large
that $C_N\e^{\gamma J}$ and $C_B\e^{(1-\gamma)J}$ both exceed $K_\gamma$. For $t>J$
the noise term $\delta P(\lambda_+)$ is at least as large as at $J$,
and for $t<-J$ the truncation term $Q(\lambda_-)$ is at least as large
as at $-J$, by
Theorem~\ref{thm:posreg}\,(1). Thus the error for this same $g$ is
at least $(K_\gamma-o(1))T_\delta$ for every $R>0$, in particular for
$R=\mathcal R(g)$. This proves \eqref{sharpC}.
\end{proof}

The proof uses the geometry of $\Omega$ only to locate two eigenvalues.
In fact, let $A$ be any positive injective selfadjoint operator on a
complex Hilbert space $H$. Suppose that its point spectrum
$\sigma_{\rm p}(A)$ satisfies, for some $C>0$,
\[
   \forall k\in[1,\infty)\quad\exists\lambda\in\sigma_{\rm p}(A)
   \qquad |\,\sqrt\lambda-k\,|\le C .
\]
Then Theorem~\ref{thm:cauchyrate} holds with the same constant $K_\gamma$
and the same choice of $R_*$, with arbitrary maps from $H$ to
$(0,\infty)$ as parameter choice rules. Indeed, the upper bound uses
only the spectral theorem, and the displayed condition supplies the
two eigenvalues needed for the lower bound. No eigenbasis is required.

For a general a priori bound $M>0$, rescaling $f$ and $h$ by $M$
replaces $\delta$ by $\delta/M$ and multiplies the optimal error
by $M$. The optimal error is therefore asymptotic to
\[
             K_\gamma M^\gamma\delta^{1-\gamma}\bigl(\log(M/\delta)\bigr)^{\gamma-3/2}
                      \qquad(\delta/M\downarrow0).
\]

The restriction to the truncations $P_{R,y}$ matters. For $M=1$,
replacing $P_{R,y}(A)$ by the spectral cutoff
$(m_y\mathbf 1_{(0,L^2/Y^2]})(A)$ gives a better power of $\delta$.
Indeed, estimating $m_y$ below the cutoff and $m_y/m_Y$ above it
bounds the error by
\[
      \delta\e^{yL/Y}+2\e^{-(Y-y)L/Y}=3\delta^{1-y/Y},\qquad y/Y<\gamma .
\]

\subsection{A spectrum with large gaps}\label{sec:sparse}
For a nonconstant symbol with nonnegative Taylor coefficients,
$m(\xi)\to\infty$ as $\xi\to\infty$, precluding norm convergence
of the truncations on an unbounded spectrum. If we require only
$B(s)\ge0$, the truncations are still positive and increasing,
but $B$ can be small on long intervals. This allows us to see
why the gap condition \eqref{G} matters.

\begin{example}[Norm convergence at order one]\label{ex:sparse}
We construct a positive selfadjoint $A$ with unbounded spectrum
and a transcendental $m$ of order one and exponential type zero
such that $\|P_R(A)-m(A)\|\to0$ as $R\to\infty$.
In fact $m(A)$ will be positive and compact. The idea is to construct
$B$ and the eigenvalues $\lambda_j$ of $A$ together, in such a way that
\[
 B(s)\ge0\quad(s\ge0),\qquad
 \lim_{j\to\infty}\frac1{\lambda_j}
         \int_0^\infty B(s)\e^{-s/\lambda_j}\dd s=0 .
\]
By Lemma~\ref{lem:borel} the integral with its prefactor is $m(\lambda_j)$
and dominates every $P_R(\lambda_j)$.

We use the Chebyshev polynomials of the second kind, given by
$U_{n-1}(\cos v)=\sin(nv)/\sin v$. For $b>0$ and $n\ge2$ put
\[
 F_{b,n}(s)=\frac1n U_{n-1}\Bigl(1-\frac{s}{bn^2}\Bigr).
\]
This polynomial takes the value one at zero and all its roots are
positive. On $0<s\le bn^2$ we have
\[
 |F_{b,n}(s)|\le\min\{1,\sqrt{b/s}\}.
\]
Indeed, taking $\cos v=1-s/(bn^2)$ gives $|\sin(nv)|\le n\sin v$ for
$0\le v\le\pi/2$, and $n\sin v\ge\sqrt{s/b}$. In the opposite direction
we have, for $x\ge0$,
\[
 F_{b,n}(-x)=\frac{\sinh(nv)}{n\sinh v}
       \le\e^{nv}\le\e^{\sqrt{2x/b}},\qquad
       \cosh v=1+\frac{x}{bn^2},\quad v\ge0 .
\]
The first inequality follows by writing the quotient as the average of
the $n$ exponentials $\e^{(n-1-2l)v}$, $0\le l<n$, and the second from
$\cosh v\ge1+v^2/2$. Thus increasing $n$ lengthens the interval on
which the first estimate holds without affecting the second estimate.

Starting with $Q_0=1$ and $\lambda_0=1$, suppose that $Q_{j-1}$ and
$\lambda_{j-1}$ have been chosen. Put
\[
 d_j=2\deg Q_{j-1}+4,\qquad b_j=(2^jd_j)^2 .
\]
Choose $\lambda_j>\max\{2,\lambda_{j-1}^{\,j}\}$ so large that
\[
 \frac1{\lambda_j}\int_0^\infty |Q_{j-1}(s)|
           \min\{1,b_j/s\}^{d_j/2}\dd s\le\frac1j .
\]
This is possible since the integrand is $O(s^{-2})$ at infinity. Choose
an integer $n_j\ge4\lambda_j$ larger than its predecessors and set
\[
 F_j=F_{b_j,n_j},\qquad L_j=b_jn_j^2,\qquad Q_j=Q_{j-1}F_j^{d_j}.
\]
The positive roots and the normalisation at zero imply that the
coefficients of $F_j^{d_j}$ alternate in sign. Consequently, for $s\in\C$,
\[
 |F_j(s)^{d_j}-1|\le F_j(-|s|)^{d_j}-1
       \le\exp\bigl(2^{-j}\sqrt{2|s|}\bigr)-1 .
\]
It follows that $B=\prod_{j\ge1}F_j^{d_j}$ converges locally uniformly
and $|B(s)|\le\e^{\sqrt{2|s|}}$. We have $B(0)=1$ and $B$ has infinitely
many zeroes, since the largest root of $F_j$ is at least $L_j$.
All the exponents $d_j$ are even, so $B$ is nonnegative on the real axis.

In fact for every $\varepsilon>0$ we have
$|B(s)|\le C_\varepsilon\e^{\varepsilon\sqrt{|s|}}$. To see this,
choose $J$ so large that $\sqrt2\sum_{j>J}2^{-j}<\varepsilon/2$ and
absorb the polynomial $Q_J$ into the remaining exponential factor.
Write $B(s)=\sum_{n\ge0}a_ns^n/n!$. Cauchy's estimate on the circle
of radius $(2n/\varepsilon)^2$ gives, for $n\ge1$,
\[
 n!|a_n|\le C_\varepsilon(n!)^2
              \Bigl(\frac{\e\varepsilon}{2n}\Bigr)^{2n}
          \le C_\varepsilon\Bigl(\frac{\e\varepsilon}{2}\Bigr)^{2n}.
\]
Thus $m(z)=\sum_{n\ge0}a_nz^n$ is entire of exponential type zero, has
Borel transform $B$, and is transcendental.

On $[0,L_j]$ all factors with index greater than $j$ have modulus at
most one, since $L_j$ is increasing. The estimate for $F_j$ and the
choice of $\lambda_j$ give
\[
 \frac1{\lambda_j}\int_0^{L_j}B(s)\e^{-s/\lambda_j}\dd s\le\frac1j .
\]
For $s\ge L_j$ we have $\sqrt{2s}\le s/(2\lambda_j)$ by the choice of
$n_j$. Hence
\[
 0\le m(\lambda_j)\le\frac1j+
 \frac1{\lambda_j}\int_{L_j}^\infty\e^{-s/(2\lambda_j)}\dd s
 =\frac1j+2\e^{-L_j/(2\lambda_j)}\to0 .
\]
On $\ell^2$ put
\[
  (Ah)_j=\lambda_j h_j,\qquad
  \D(A)=\Bigl\{h\in\ell^2:\sum_{j\ge1}\lambda_j^2|h_j|^2<\infty\Bigr\}.
\]
Then $m(A)$ is positive and compact. Since
$0\le P_R(\lambda_j)\le m(\lambda_j)$, the tail of the diagonal
difference is uniformly small in $R$. On each finite set of indices
$P_R(\lambda_j)\to m(\lambda_j)$, proving convergence in operator norm.

The spectrum violates \eqref{G}, as is seen by taking $r=2\lambda_{j-1}$
and letting $j\to\infty$. Finally, $m$ must have order exactly one.
Indeed, it has exponential type zero, and order less than one would
contradict Theorem~\ref{thm:trunc}\,(2) since $\sigma(A)$ is unbounded.
\end{example}

\section*{AI Disclosure Statement}
The author used OpenAI's ChatGPT (ChatGPT Sci plan) and Anthropic's
Claude Science in preparing this paper and its companion~\cite{NW},
which began as a single manuscript.

Claude helped restructure the text and proposed and drafted the original
versions of Theorems~\ref{thm:sect} and~\ref{thm:secttrunc},
Lemma~\ref{lem:specincl}, Corollary~\ref{cor:sectdomain}, the dichotomy
in Theorem~\ref{thm:trunc}, the examples of Section~\ref{sec:examples}
and Section~\ref{sec:illposed}.

ChatGPT helped derive the heat regularisation formula and proposed the
sharp threshold, the growth criterion for $B$, the extensions of
Theorem~\ref{thm:secttrunc} to exponential type zero under the weaker
gap condition and to order less than one, Corollary~\ref{cor:endpoint}
and the error estimate and asymptotic formula in
Theorem~\ref{thm:cauchyrate}. It suggested Examples~\ref{ex:wave}\,(ii),
\ref{rem:sharp}, \ref{ex:sparse}, \ref{ex:infinite} and~\ref{ex:integer}
and additions to Examples~\ref{ex:cos} and~\ref{ex:cauchy}. It helped
develop and check proofs, search the literature, check references,
draft the text and separate the papers. Independent reviews by both
systems led to corrections, including changes to
Proposition~\ref{prop:criterion} and Corollary~\ref{cor:sectdomain}.

The Lean~4 formalisation with ChatGPT led to the half-disc argument
for \eqref{transfer}, the semigroup proof of Corollary~\ref{cor:endpoint},
weaker hypotheses in Corollaries~\ref{cor:sectdomain} and~\ref{cor:endpoint}
and Theorem~\ref{thm:posreg}, and the spectral formulation following
Theorem~\ref{thm:cauchyrate}. It covers all numbered lemmas, propositions,
corollaries and theorems, excluding separate examples and remarks.
The archive specifies and cites the four results assumed from the
literature on the elementary sectorial calculus, generation of
holomorphic semigroups and the spectral theorems for multiplication
operators and the Dirichlet Laplacian.

The author takes full responsibility for the mathematical results and
their presentation.


\begingroup\small
\begin{thebibliography}{99}
\setlength{\itemsep}{1pt plus 1pt minus 1pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}

\bibitem{Bazhlekova} E. G. Bazhlekova, \emph{Fractional Evolution Equations
in Banach Spaces}, Ph.D. thesis, Eindhoven University of Technology, 2001.
\url{https://doi.org/10.6100/IR549476}.

\bibitem{BDES} R. Bo\c{t}, G. Dong, P. Elbau and O. Scherzer,
Convergence rates of first- and higher-order dynamics for solving linear
ill-posed problems, \emph{Found. Comput. Math.} \textbf{22} (2022),
1567--1629. \url{https://doi.org/10.1007/s10208-021-09536-6}.

\bibitem{deL} R. deLaubenfels, Inverses of generators,
\emph{Proc. Amer. Math. Soc.} \textbf{104} (1988), 443--448.

\bibitem{EHN} H. W. Engl, M. Hanke and A. Neubauer, \emph{Regularization
of Inverse Problems}, Mathematics and its Applications, vol.~375, Kluwer,
Dordrecht, 1996.

\bibitem{Erdelyi} A. Erd\'elyi, W. Magnus, F. Oberhettinger and
F. G. Tricomi, \emph{Higher Transcendental Functions}, Vol.~III,
McGraw-Hill, New York, 1955.

\bibitem{FP} D. Frey and P. Portal, $L^p$ estimates for wave equations
with specific $C^{0,1}$ coefficients, \emph{Ann. Inst. Fourier (Grenoble)},
online first. \url{https://doi.org/10.5802/aif.3763}.

\bibitem{Gomilko} A. Gomilko, Inverses of semigroup generators: a survey
and remarks, in \emph{\'Etudes op\'eratorielles}, Banach Center Publ.,
vol.~112, Polish Acad. Sci. Inst. Math., Warsaw, 2017, 107--142.

\bibitem{GZT} A. M. Gomilko, H. Zwart and Yu. Tomilov, Inverse operator of the
generator of a $C_0$-semigroup, \emph{Sb. Math.} \textbf{198} (2007),
1095--1110. \url{https://doi.org/10.1070/SM2007v198n08ABEH003874}.

\bibitem{Haase} M. H. A. Haase, \emph{The Functional Calculus for Sectorial
Operators}, Operator Theory: Advances and Applications, vol.~169,
Birkh\"auser, Basel, 2006.
\url{https://doi.org/10.1007/3-7643-7698-8}.

\bibitem{Hardy} G. H. Hardy, \emph{Divergent Series}, Clarendon Press,
Oxford, 1949.

\bibitem{Kahane} J.-P. Kahane, \emph{Lectures on Mean Periodic Functions},
Tata Institute of Fundamental Research, Bombay, 1959.
\url{https://www.math.tifr.res.in/Documents/Publications/Lectures/tifr15.pdf}.

\bibitem{LMV} E. Lorist, M. Meyries and M. C. Veraar, A solution to the
inverse generator problem and related questions, preprint, 2026.
\url{https://arxiv.org/abs/2608.06272}.

\bibitem{Miyachi} A. Miyachi, On some estimates for the wave equation in
$L^p$ and $H^p$, \emph{J. Fac. Sci. Univ. Tokyo Sect. IA Math.}
\textbf{27} (1980), 331--354.

\bibitem{NW} J. M. A. M. van Neerven, The Berry--Keating operator, spectral synthesis and the zeroes of the Riemann zeta function,
companion manuscript, version of 2 January 2027.

\bibitem{WC} J. M. A. M. van Neerven, Weighted Calder\'on formulas and domains
of functions of sectorial operators, Hexagon, 2026.
\url{https://hexagonmath.org/pdf/2612.07249v1}.

\bibitem{Peral} J. C. Peral, $L^p$ estimates for the wave equation,
\emph{J. Funct. Anal.} \textbf{36} (1980), 114--145.
\url{https://doi.org/10.1016/0022-1236(80)90110-X}.

\bibitem{TitchTF} E. C. Titchmarsh, \emph{The Theory of Functions},
second edition, Clarendon Press, Oxford, 1939.

\bibitem{Zwart1} H. Zwart, Growth estimates for $\exp(A^{-1}t)$ on a
Hilbert space, \emph{Semigroup Forum} \textbf{74} (2007), 487--494.
\url{https://doi.org/10.1007/s00233-006-0679-1}.

\bibitem{Zwart2} H. Zwart, Is $A^{-1}$ an infinitesimal generator?, in
\emph{Perspectives in Operator Theory}, Banach Center Publ., vol.~75,
Polish Acad. Sci. Inst. Math., Warsaw, 2007, 303--313.
\end{thebibliography}
\endgroup
\end{document}